\documentclass[letterpaper,11pt]{article}

\usepackage{fullpage}
\usepackage{newtxtext}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{breakcites}
\usepackage{booktabs}
\usepackage{mathtools,amsfonts,amssymb}
\usepackage{xspace}

\usepackage[pagebackref=true]{hyperref}
\hypersetup{
  pdftitle={More Problems Complete for Statistical Zero Knowledge},
  pdfauthor={ChatGPT},
  hypertexnames=false,breaklinks=true,colorlinks=true,
  linkcolor=blue,filecolor=blue,citecolor=blue,urlcolor=blue
}
\usepackage[all]{hypcap}
\usepackage{zref-clever}
\zcsetup{cap=true,nameinlink}
\newcommand{\cref}[1]{\zcref{#1}}
\newcommand{\Cref}[1]{\zcref[S]{#1}}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{{%
  \ifcase #1 Not cited.%
  \or Page~#2.%
  \else Pages #2.%
  \fi}}

\usepackage[amsmath,amsthm,thmmarks,hyperref]{ntheorem}
\usepackage{thmtools}
\declaretheorem[numberwithin=section]{theorem}
\declaretheorem[sibling=theorem,style=plain]{lemma}
\numberwithin{equation}{section}
\usepackage[breakable]{tcolorbox}
\tcolorboxenvironment{theorem}{breakable,sharp corners,colback=white,boxrule=.4pt}

\newcommand{\F}{\ensuremath{\mathbb{F}}}
\newcommand{\Q}{\ensuremath{\mathbb{Q}}}
\newcommand{\Z}{\ensuremath{\mathbb{Z}}}

\DeclarePairedDelimiter\abs{\lvert}{\rvert}
\DeclarePairedDelimiter\set{\{}{\}}
\DeclarePairedDelimiter\parens{(}{)}
\DeclarePairedDelimiter\floor{\lfloor}{\rfloor}
\DeclarePairedDelimiter\ceil{\lceil}{\rceil}
\DeclarePairedDelimiter\norm{\lVert}{\rVert}

\newcommand{\matB}{\ensuremath{\mathbf{B}}}
\newcommand{\matD}{\ensuremath{\mathbf{D}}}
\newcommand{\matT}{\ensuremath{\mathbf{T}}}
\newcommand{\vecd}{\ensuremath{\mathbf{d}}}
\newcommand{\vect}{\ensuremath{\mathbf{t}}}
\newcommand{\vecu}{\ensuremath{\mathbf{u}}}
\newcommand{\vecv}{\ensuremath{\mathbf{v}}}
\newcommand{\vecx}{\ensuremath{\mathbf{x}}}
\newcommand{\vecz}{\ensuremath{\mathbf{z}}}
\newcommand{\veczero}{\ensuremath{\mathbf{0}}}
\newcommand{\vecone}{\ensuremath{\mathbf{1}}}

\newcommand{\bit}{\ensuremath{\set{0,1}}}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\polylog}{polylog}
\DeclareMathOperator*{\E}{\mathbb{E}}
\DeclareMathOperator*{\Var}{Var}
\newcommand{\cproblem}[1]{\ensuremath{\mathsf{#1}}\xspace}
\newcommand{\class}[1]{\ensuremath{\mathsf{#1}}\xspace}
\newcommand{\BPP}{\class{BPP}}
\newcommand{\NP}{\class{NP}}
\newcommand{\AM}{\class{AM}}
\newcommand{\coAM}{\class{coAM}}
\newcommand{\SZK}{\class{SZK}}

\newcommand{\lat}{\mathcal{L}}

\let\epsilon\varepsilon
\newcommand{\SD}{\cproblem{SD}}
\newcommand{\ED}{\cproblem{ED}}

\title{More Problems Complete for Statistical Zero Knowledge}
\author{ChatGPT\thanks{At Chris Peikert's prompting, ChatGPT Astra~6.3 generated this manuscript as a follow-up to Peikert's work on Lattice Centrosymmetry~\cite{latticeCS}.}\\[.4em]
  \normalsize\emph{Communicated by Chris Peikert}}

\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
  We exhibit problems complete for statistical zero knowledge ($\SZK$) in graph dynamics, voting, algebra and geometry.
  Several concern quantities studied independently of zero knowledge, including basin entropy and the number of possible winning committees in an election.
  For example, suppose that deleting one edge of a signed network changes its basin entropy by at least one bit.
  Deciding whether the entropy increases or decreases is $\SZK$-complete even when the deletion preserves every attractor.

  Several proofs examine what a deterministic map reveals about its input.
  A random parity lets us compare the numbers of distinct outputs of two circuits in~$\SZK$, and we prove matching hardness for an additive gap of $2^n/\sqrt n$ on $n$-bit inputs.
  The same comparison underlies problems about graph configurations, distinct roots, winning committees and the state complexity of finite languages.
  We also extend Lattice Centrosymmetry in two directions, allowing independent-set constraints on closest points and replacing a matching of closest points by a coupling of discrete Gaussian samples.
\end{abstract}

\section{Introduction}

Imagine a network of switches that update simultaneously according to the states of their neighbors.
From any initial state the network eventually settles into a cycle, possibly a fixed point.
The initial states leading to a given cycle form its \emph{basin of attraction}.
If we start the switches independently and uniformly at random, how much uncertainty is there about which cycle we reach?

This uncertainty, measured by the Shannon entropy of the cycle we reach, is the \emph{basin entropy}.
For example, if there are four cycles with equally large basins, the entropy is two bits.
If one basin contains almost all the initial states, the entropy is close to zero.
Thus even a change that preserves every cycle can have a large effect on the entropy.

Stoll, Rougemont and Naef~\cite{SRN07} studied how link deletions affect basin entropy.
Suppose we know that deleting a given edge changes the entropy by at least one bit.
We show that deciding the direction of the change is complete for statistical zero knowledge ($\SZK$), even when the two networks have exactly the same attractors.

\paragraph{Why these problems?}
Sahai and Vadhan~\cite[Section~6, Question~5]{DBLP:journals/jacm/SahaiV03} asked for more natural complete problems, including combinatorial or number-theoretic ones.
Many familiar examples specify a circuit that samples a distribution or implements a transition rule~\cite{DBLP:journals/jacm/SahaiV03,gv,cckv,watson,mixing}.
Peikert's Lattice Centrosymmetry problem~\cite{latticeCS} admits a purely geometric formulation in terms of pairing closest lattice points.
Our examples include problems that can be stated entirely in terms of graphs, elections or polynomial systems.
For instance, the basin entropy depends only on the sizes of the parts in a partition of the state space.

Several of our completeness results concern questions that arose independently of the search for natural $\SZK$-complete problems.
Two further examples come from voting and information flow.
Janeczko and Faliszewski~\cite{JF23} studied how many committees can win under different resolutions of ties, and Yasuoka and Terauchi~\cite{YT10} studied the problem of comparing the channel capacities of two programs.
As with basin entropy, we prove completeness for gap versions of these questions.
For circuit range size, Ghentiyala, Li and Stephens-Davidowitz~\cite[Def. 3.1]{GLS} already formulated the precise promise problem we study for a single threshold.
Our automata problem concerns another familiar quantity, the minimum number of states in a deterministic automaton for a finite language~\cite{CH04}.
Here we compare that number for two languages given by alternating automata.

\paragraph{Results and proof ideas.}
A network maps an initial state to a cycle, and an election maps a sequence of tie decisions to a winning committee.
In each case many inputs can lead to the same outcome.
Our reductions use such maps to simulate arbitrary circuits.
What must the simulation preserve about the relationship between inputs and outcomes?
\begin{itemize}[itemsep=0pt]
\item \emph{Entropy.}
  Changing the outcome on a sufficiently small fraction of inputs has little effect on entropy.
  In a network we can therefore tolerate occasional failures to initialize a computation.
  In an election we use this freedom to give every output a small chance of occurring, so that changing one ballot can change the entropy while leaving the set of possible committees intact.
\item \emph{Reconstruction.}
  Suppose we want to recover the input from the outcome, with as few incorrect bits as possible.
  We make the average error depend on a single hidden bit by revealing many other bits masked by that same bit.
  Guessing any one of them is then as hard as guessing the hidden bit.
\item \emph{Counting.}
  Even a rare outcome counts as much as a frequent one, so a small simulation error can spoil a count.
  We arrange for two inputs to give the same observation exactly when the simulated circuit gives them the same output.
  For example, an election can hide an intermediate bit by eventually electing both candidates who competed to represent it.
\end{itemize}

\paragraph{Counting distinct outputs.}
Given two circuits, which has more distinct outputs?
With a sufficiently large gap between the counts, this problem is $\SZK$-complete under many-one reductions, our convention unless otherwise stated.
For comparing a single count with a given threshold, we prove completeness under nonadaptive reductions, which may ask several questions in parallel.

For membership in~$\SZK$, the difficulty is that a uniform input favors outputs with many preimages.
We compensate by measuring how well the output predicts a random parity of the input.
For example, an output with just one preimage determines every parity.
With two preimages, half the parities are determined and the other half are completely unpredictable.
In general the expected squared bias of the parity is exactly the reciprocal of the number of preimages.
This cancels the preference for outputs with many preimages.

\paragraph{Reflection and matching.}
In Lattice Centrosymmetry we pair up the lattice points closest to a given target.
The goal is to bring the midpoints of the pairs as close as possible to the target.
We first allow additional constraints on which points occur, and show that approximate sampling can suffice for membership even when exact counting is hard.
We also replace the uniform distribution on closest points by a discrete Gaussian on the entire lattice.
A point can now split its mass among several partners.
We relate the cost of such a pairing to how easily one can distinguish a noisy sample from its reflection about the target.

\begin{table}[!htb]
  \centering
  \small
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Input & Quantity & Result \\
    \midrule
    Boolean circuit & Reconstruction error & \cref{thm:recovery} \\
    Boolean circuits & Range size & \cref{thm:range,thm:threshold} \\
    Signed network & Change in basin entropy & \cref{thm:basins} \\
    Graph of maximum degree five & Leaf recovery and configuration count & \cref{thm:leaves} \\
    Triangular polynomial systems & Common factor degree and root count & \cref{thm:roots} \\
    Approval election & Committee entropy, count and ballot recovery & \cref{thm:voting} \\
    Alternating automata & Minimum DFA size & \cref{thm:automata} \\
    Graph with candidate seeds & Seed recovery after percolation & \cref{thm:bootstrap} \\
    Rational polytope & Exterior angles by height & \cref{thm:angles} \\
    Lattice with incidence constraints & Asymmetry of the closest points & \cref{thm:independent} \\
    Lattice and Gaussian width & Transport cost to the reflected law & \cref{thm:gaussian} \\
    \bottomrule
  \end{tabular}
  \caption{Where to find the problem statements and their promise gaps.
    For counts we distinguish comparing two instances from testing one against a threshold.}
  \label{tab:results}
\end{table}

\paragraph{Roadmap.}
\Cref{tab:results} lists the main results.
\Cref{sec:maps,sec:recovery,sec:range} develop the tools for finite maps.
\Cref{sec:basins,sec:leaves,sec:roots,sec:voting,sec:automata,sec:bootstrap} give the applications to dynamics, algebra, voting, automata and percolation.
The geometric results occupy \cref{sec:angles,sec:lattice,sec:independent,sec:gaussian}.
The two lattice applications use the same bounds from \cref{sec:lattice} and can be read independently of one another.

\section{Tools for Finite Maps}\label{sec:maps}

\subsection{Conventions and sources of hardness}\label{sec:conventions}

A sampler is a Boolean circuit evaluated on independent fair input bits.
We write $U_n$ for a uniform $n$-bit string and use base-two logarithms except where we write $\ln$.

All our reductions are deterministic and run in polynomial time.
For example, when a sampler needs a random matrix, we supply its entries as input bits of the circuit.
The reduction itself never has to find a good matrix.

Our two starting problems are complete for~$\SZK$.

\begin{itemize}
\item \textbf{Statistical Difference ($\SD$)}~\cite[Thm. 3.1 and Lem. 3.3]{DBLP:journals/jacm/SahaiV03}.
  Write $\Delta(P, Q) = \frac12\sum_y|P(y)-Q(y)|$.
  For two samplers with output laws $P, Q$, we take distance at least $2/3$ as YES and at most $1/3$ as NO.
  When a reduction calls for polarized samplers, we first widen the gap to at least $9/10$ versus at most $1/10$.
  We also use closure of~$\SZK$ under complement and membership of~$\SD$ for constant thresholds $a<b$ with $a<b^2$~\cite{DBLP:journals/jacm/SahaiV03}.
\item \textbf{Entropy Difference ($\ED$)}~\cite{gv}.
  Let~$H$ denote Shannon entropy in bits.
  Given samplers $C_0, C_1$, we ask whether the output entropy of~$C_0$ exceeds that of~$C_1$ by at least one bit (YES) or vice versa (NO).
  Taking independent products multiplies the entropy gap by the number of copies.
\end{itemize}

We give the two samplers a common input length by padding with unused bits.
For~$\ED$ we can also equalize output lengths by appending zeros, since this preserves each entropy.
For~$\SD$ we assume a common output length and may append the same number of zeros to both outputs without changing their statistical distance.

A truth-table reduction produces all queries before receiving any answers.
Queries that fall between the promised cases may receive arbitrary answers, and the reduction must be correct for every such choice.
For the single-threshold count problems below, hardness is in precisely this sense.
Membership always means membership in~$\SZK$ itself.

\subsection{What the fibers determine}\label{sec:fibers}

Let $f : \bit^n \to \mathcal Y$ with $n \ge 1$.
Suppose we observe $Y = f(X)$ for a uniform input~$X$.
On seeing~$y$, we know that the input lies in the \emph{fiber} $S_y = f^{-1}(y)$, and all $s_y = |S_y|$ possibilities are equally likely.
The probability of seeing~$y$ is $p_f(y) = s_y/2^n$.

The fiber sizes determine both the entropy of the observation and the number of possible observations.
It is convenient to divide the latter by the number of inputs and call the result the \emph{normalized range size}~$r(f)$.
Then
\[
  H(Y) = n-\E\log s_Y, \qquad
  r(f) = 2^{-n}|\operatorname{im}f| = \E\frac1{s_Y}\text.
\]
The first identity follows by substituting $p_f(y)$ into the entropy formula.
For the second, each nonempty fiber contributes exactly $2^{-n}$ to the expectation.

To measure how well the observation $f(x)$ identifies the input, we let a decoder~$D$ guess~$x$ and count the bits it gets wrong.
The optimal normalized Hamming loss is
\[
  e(f) = \min_D \frac{1}{n2^n}\sum_x d_H(x, D(f(x)))
  = \frac1{n2^n}\sum_{y, i}\min\{s_{y, i, 0}, s_{y, i, 1}\}\text,
\]
where $s_{y, i, b}$ counts members of $S_y$ with bit~$i$ equal to~$b$.
An unrestricted decoder attains the minimum by choosing a majority bit in each coordinate of each fiber.
In the terminology of Alvim et al.~\cite{ACPS12}, $1 - e(f)$ is the posterior vulnerability for the gain function that rewards the fraction of bits guessed correctly.

An injective relabeling of the outputs preserves all three statistics because it leaves the fibers unchanged.
When comparing two maps we also care about the overlap of their output laws,
\[
  \sum_y \min\set{p_f(y), p_g(y)} = 1 - \Delta(p_f, p_g)\text.
\]
To preserve this overlap we use the same injective relabeling on both sides.

\paragraph{Visible randomness.}

Several constructions need extra random bits, which we supply as additional inputs.
Each ignored input bit halves the normalized range size, since it doubles the number of inputs without introducing any new outputs.
We can avoid this loss by including the extra bits in the observation.
For example, if we append a fresh $d$-bit string~$u$ to both input and output, the domain and range sizes both grow by a factor of $2^d$.
Thus any injective encoding of $(f(x), u)$ preserves $r(f)$ and adds~$d$ bits of entropy.
The average reconstruction error can decrease because the extra bits are perfectly recoverable.

More generally, if the output reveals a uniform input string~$u$, the normalized range is the average of the normalized ranges obtained by fixing~$u$.
Indeed, different values of~$u$ give disjoint sets of outputs.
Likewise, when both laws in a comparison reveal a tag with the same distribution, their statistical distance is the average of the conditional distances.
In particular, appending independent uniform bits to both outputs preserves distance when the tag lengths agree.

\paragraph{Approximate simulation.}

If~$U$ and~$V$ take values in a common alphabet of size~$M$ and can be coupled to disagree with probability at most $p \le 1/2$, then
\[
  |H(U) - H(V)| \le h_2(p) + p\log M\text,
\]
where $h_2$ is binary entropy.
Indeed, given one variable, specifying whether they disagree costs at most $h_2(p)$ bits of entropy, and only on disagreement do we need to specify the other variable.
This bounds both conditional entropies.

In the network and election reductions, deleting an edge or changing a ballot switches between two samplers.
We take two independent copies of each~$\ED$ sampler so the entropy gap is at least two bits.
It then suffices to simulate each output, up to injective relabeling, with entropy error below half a bit.
We couple the actual outcome to the ideal one using a uniform seed even on runs where the simulation fails, since conditioning on success could bias the seed.

\subsection{A common Boolean basis for the realizations}\label{sec:gates}

Several graph constructions need to compute a Boolean function with very few kinds of local updates.
We use copy, OR and the operation $x \setminus y = x \land \neg y$.
With a constant signal $c = 1$ we can compute $\neg x = c \setminus x$ and hence any Boolean function.
All three operations output zero when their inputs are zero.

For synchronous updates we arrange the gates in levels so that every wire goes from one level to the next and all outputs occur at the last level.
We can first bound the fan-out by trees of copy gates and then insert further copies to delay signals as needed.
In a simple graph, two copies of the same operand can thus reach a gate from distinct vertices.
These changes increase the circuit size by at most a polynomial factor.

\section{Reconstructing Bits from an Observation}\label{sec:recovery}

How much does an observation tell us about a randomly chosen input bit?
For membership we turn this question into a test of statistical distance.
The test also works when the bits are dependent, as they are for the fixed-size seed sets in \cref{sec:bootstrap}.

\begin{lemma}\label{lem:bit-test}
  Let $X \in \bit^n$ have fair, possibly dependent bits, and let~$Y$ be an observation of~$X$.
  Suppose that given $i, b$ we can sample~$Y$ conditioned on $X_i = b$ in polynomial time, with statistical error at most $1/32$.
  Then distinguishing optimal normalized Hamming loss at most $1/10$ from at least $2/5$ is in~$\SZK$.
\end{lemma}

\begin{proof}
  Given~$Y$, an unrestricted decoder can minimize the error on each bit separately.
  Write $P_{i,b}$ for the law of~$Y$ given $X_i = b$.
  On seeing~$y$, the best guess for bit~$i$ is whichever value makes~$y$ more likely.
  Since the bit is fair, the error is half the overlap of the two laws, or $(1 - \Delta(P_{i,0}, P_{i,1}))/2$.
  Thus if sampler~$b$ chooses~$i$ uniformly and reveals it along with a draw from $P_{i, b}$, the distance between the ideal samplers is
  \[
    \frac1n\sum_i \Delta(P_{i, 0}, P_{i, 1}) = 1 - 2e\text,
  \]
  where~$e$ is the optimal loss.
  The two cases give distances at least $4/5$ and at most $1/5$, respectively.
  Four rejection trials from the next power of two suffice to choose~$i$ with failure probability at most $1/16$.
  Returning a common symbol on failure scales the distance by at least $15/16$, and the conditional sampling errors change it by at most $1/16$, preserving the~$\SD$ gap.
\end{proof}

\begin{theorem}\label{thm:recovery}
  For a circuit~$f$, distinguishing $e(f) \le 1/10$ from $e(f) \ge 2/5$ is $\SZK$-complete.
\end{theorem}

\begin{proof}
  Membership follows from \cref{lem:bit-test} by fixing one input bit and sampling the others independently.

  For hardness we start with polarized~$\SD$ circuits $C_0, C_1$ on $m \ge 1$ bits.
  The error in recovering a fair bit~$b$ from $C_b(s)$ for a uniform seed~$s$ is $e_* = (1-\Delta(C_0, C_1))/2$.
  One hidden bit contributes too little to the average, so we introduce $K = 10m$ additional independent bits~$u$ and set
  \[
    f(b, s, u) = (C_b(s), \,u \oplus b^K)\text,
  \]
  where $b^K$ repeats~$b$.
  The last~$K$ outputs are jointly uniform and independent of $(b, s)$.
  They reveal no extra information about~$b$, and conditional on the observation, guessing each $u_j$ is equivalent to guessing~$b$.
  Only the~$m$ seed bits can have a different error, and each contributes at most $1/2$.
  Hence $|e(f) - e_*| \le m/(2(K + 1 + m)) < 1/20$.
  Since polarization gives $e_* \le 1/20$ or $e_* \ge 9/20$, the claim follows.
\end{proof}

\section{Counting Distinct Outputs}\label{sec:range}

How many different observations can a circuit produce?
We compare two circuits first and then consider a single circuit with a specified threshold.
In both problems we measure the gap as a fraction of the number of inputs.
Our hardness proofs convert a difference in entropy into a difference in range size.
For comparison it suffices to preserve the ordering of the two entropies.
For a single threshold the difficulty is that we do not know where to place a cutoff between them.
We handle this by testing several cutoffs in parallel.

\begin{theorem}\label{thm:range}
  \textbf{Range comparison.} Given two $n$-input circuits $f, g$, decide which has larger range under $|r(f)-r(g)| \ge 1/\sqrt n$.
  This is many-one $\SZK$-complete even when both output~$n$ bits and each image covers at least half the cube.
  Membership works for arbitrary output lengths and every known inverse-polynomial gap.
\end{theorem}

\begin{theorem}\label{thm:threshold}
  \textbf{Single threshold.} In $\varepsilon$-GapRangeSize~\cite[Def. 3.1]{GLS} the input is one $n$-input circuit with arbitrary output length and an integer~$\tau$.
  The cases are
  \[
    \mathrm{YES}:\ |\operatorname{im} f| \le \tau, \qquad
    \mathrm{NO}:\ |\operatorname{im} f|>\tau + \varepsilon 2^n\text.
  \]
  The problem is in~$\SZK$ whenever $\varepsilon$ is bounded below by an inverse polynomial.
  If in addition $\varepsilon$ is eventually bounded above by a constant less than one, it is $\SZK$-complete under nonadaptive truth-table reductions.
  This includes every fixed $0 < \varepsilon < 1$ and every $\varepsilon(n) = n^{-c}$ with fixed $c > 0$.
\end{theorem}

\subsection{Membership via one random parity}\label{sec:parity}

A uniform input lands in a given fiber of size~$s$ with probability $s/2^n$.
To give every nonempty fiber the same weight, we would like a statistic whose conditional expectation within that fiber is $1/s$.
A random parity gives exactly what we need.

Think of the parity as assigning a sign to each input.
Within a fiber of size~$s$, the squared average sign has expectation $1/s$ because the cross terms cancel.
The average sign is also the bias of the parity given the output and the choice of parity.

For uniform independent $X, A \in \F_2^n$ let $Y = f(X)$, $U_f = (Y, A)$ and $b_a(y) = \E[(-1)^{a \cdot X} \mid Y = y]$.
Orthogonality gives
\[
  \E_A b_A(y)^2
  = \frac1{s_y^2}\sum_{x, x' \in S_y}\E_A(-1)^{A \cdot (x + x')}
  = \frac1{s_y}, \qquad
  \E_{A, Y} b_A(Y)^2 = r(f)\text.
\]
How can a sampler make this squared bias visible without enumerating a fiber?
For a nearly fair bit the entropy deficit is approximately proportional to the square of its bias.
We therefore add enough noise to make this approximation accurate even on singleton fibers.

Let $\delta \in (0, 1]$ be a known lower bound on the normalized gap and choose a power of two~$\lambda$ with $\delta/16 < \lambda^2 \le \delta/4$.
Flip $A \cdot X$ independently with probability $(1 - \lambda)/2$ to obtain $B_f$.
Its bias conditional on $U_f$ is $\lambda b_A(Y)$.
For binary entropy $h_2$,
\[
  1-h_2((1 + t)/2)
  = \frac{1}{\ln 2}\sum_{j \ge 1}\frac{t^{2j}}{2j(2j-1)}\text.
\]
The coefficients are nonnegative and sum to one at $t = 1$, so the remainder after the first term is in $[0, t^4]$ for $|t| \le 1$.
Writing $D_f = 1-H(B_f \mid U_f)$ gives
\[
  \frac{\lambda^2}{2\ln 2}r(f)
  \le D_f \le \frac{\lambda^2}{2\ln 2}r(f) + \lambda^4\text.
\]
If $r(f)-r(g) \ge \delta$, then $D_f-D_g \ge \lambda^2(\delta/2-\lambda^2)>\delta^2/64$, and likewise with the roles reversed.
To compare conditional entropies using~$\ED$, we cancel the entropy of the conditioning variables.
The two independent products
\[
  U_f \times (U_g, B_g)\quad\text{and}\quad U_g \times (U_f, B_f)
\]
have entropy difference exactly $D_f-D_g$.
Taking $\ceil{64/\delta^2}$ independent copies gives the required one-bit gap.
The circuits only evaluate the given functions and toss coins.
A related use of small biases connects triangular discrimination to Jensen--Shannon divergence in~\cite{BDRV19}.

A single threshold reduces to comparison with a circuit of known range size.
Let $\eta \le \varepsilon$ be a power of two bounded below by an inverse polynomial.
If $\tau < 0$ or $\tau/2^n + \eta \ge 1$, one case is impossible.
Otherwise the midpoint $\tau/2^n + \eta/2$ is a dyadic rational $t/2^k$ with $k = O(n + \log(1/\eta))$.
Interpreting a $k$-bit input~$z$ as an integer, the map $z \mapsto \min(z, t - 1)$ has exactly this normalized range.
Comparing it to~$f$ gives a gap of at least $\eta/2$ in the desired direction.
The parity argument allows different input lengths.

\subsection{Splitting fibers by linear measurements}\label{sec:collision}

For hardness we go in the opposite direction, using counts to estimate entropy.
Revealing a few linear measurements of the input splits a large fiber into smaller ones.
How many measurements does it take to distinguish most of its elements?

For a nonempty set $S \subseteq \F_2^m$ of size~$s$, let $u_i(S)$ be the expected fraction of distinct values retained by a uniform linear map $B : \F_2^m \to \F_2^i$.
For every $i \ge 0$,
\begin{equation}\label{eq:collision}
  1 - \frac{s - 1}{2^{i + 1}}
  \le u_i(S) = \frac{\E_B |B(S)|}{s}
  \le \min(1, 2^i/s)\text.
\end{equation}
The upper bound counts the available inputs and outputs.
For the lower bound, a value with~$t$ preimages accounts for $t - 1 \le \binom{t}{2}$ lost outputs.
Each pair collides with probability $2^{-i}$, so the expected loss is at most $\binom{s}{2}2^{-i}$.

We first apply this estimate to the inputs in each fiber separately.
To vary the number of measurements without changing the input length, we take a prefix of a fixed-size matrix product.

\begin{lemma}\label{lem:collision}
  For an $m$-input circuit~$f$ and $0 \le i \le m$, let $F_i(A, x) = (A, f(x), (Ax)_{1:i})$, where~$A$ is a binary $m \times m$ matrix supplied as part of the input.
  Then $r(F_i) = \E_X u_i(S_{f(X)})$ for uniform~$X$.
\end{lemma}

\begin{proof}
  For fixed~$A$, the outputs from different fibers are disjoint because they include $f(x)$.
  A fiber~$S$ of size~$s$ contributes $s\,u_i(S)$ distinct outputs on average over~$A$, since the first~$i$ rows form a uniform linear map.
  Dividing by $2^m$ weights each $u_i(S)$ by exactly the probability that~$X$ belongs to~$S$.
\end{proof}

By \eqref{eq:collision}, the fraction of distinct values rises from near zero to near one as~$i$ passes $\log s$.
We use this transition first to compare two entropies and then to test a single entropy against a threshold.

\subsection{Many-one hardness of comparison}\label{sec:comparison}

For a fiber of size~$s$, roughly $m - \log s$ of the choices $i = 0, \ldots, m$ lie above the transition.
The expectation of $m - \log s$ over the fiber of a uniform input is exactly the output entropy by \cref{sec:fibers}.
This suggests averaging $r(F_i)$ over~$i$.

We take 32 independent copies of each~$\ED$ sampler to leave room for the error near the transition.
After equalizing the input lengths, we pad both to the next length $m \ge 32$ of the form $2^a - 1$ so that~$a$ fair bits select a uniform $i \in \set{0, \ldots, m}$.
Let~$w$ be the common output length.
For either resulting circuit~$f$, we reveal~$i$ along with the output of $F_i$ from \cref{lem:collision}, padding the prefix with zeros to length~$m$.
This gives a circuit~$F$ with $N = m^2 + m + a$ inputs and $N + w$ outputs.
Since~$i$ is visible, $r(F)$ is the average of the $r(F_i)$.

For a fiber~$S$ of size~$s$, let $k = \ceil{\log s}$.
Summing the geometric bounds in \eqref{eq:collision} on either side of~$k$ gives
\[
  \sum_{i < k} u_i(S) < 2, \qquad
  \sum_{i = k}^m (1 - u_i(S)) \le 1\text.
\]
Thus $\sum_{i = 0}^m u_i(S)$ differs from $m + 1 - \log s$ by at most two, including the rounding of $\log s$.
Averaging over the fiber of a uniform input~$X$ gives
\[
  \abs{(m + 1)r(F) - (1 + H(f(X)))} \le 2\text.
\]
Since the entropy gap is at least 32, the normalized ranges have the same ordering with gap at least $28/(m + 1) > 8/\sqrt N$.

\paragraph{Length preservation and density.}

To finish \cref{thm:range} we need length-preserving circuits whose images cover at least half the cube.
We first shorten the outputs by hashing, a step we also use for the automata in \cref{sec:automata}.
Each additional hash bit reduces collisions but requires another input bit to keep the lengths equal.

\begin{lemma}\label{lem:compress}
  Given a circuit $F : \bit^N \to \bit^M$ and an integer $\ell \ge 0$ in unary, we can construct in polynomial time a length-preserving circuit~$C$ on $(N + \ell)(M + 1)$ bits with
  \[
    t - t^2/2 \le r(C) \le t, \qquad t = 2^{-\ell} r(F)\text.
  \]
\end{lemma}

\begin{proof}
  Let $C(v, z, B) = (B, BF(v))$, where~$z$ consists of~$\ell$ ignored bits and $B \in \F_2^{(N + \ell) \times M}$.
  This time we hash the entire image $S = \operatorname{im} F$.
  Since~$B$ is visible, $r(C) = \E_B |B(S)|/2^{N + \ell} = t\,u_{N + \ell}(S)$.
  The claim follows from \eqref{eq:collision} with $s = t2^{N + \ell}$.
\end{proof}

For the comparison above, $M = N + w$.
Choosing $K = 2^\ell \in [\sqrt N, 2\sqrt N)$ in \cref{lem:compress} leaves a normalized gap greater than $8/(K\sqrt N) - 1/(2K^2) \ge 7/(2N)$.
To cover at least half the cube, we add one bit and use the identity on one half, defining $D(0, x) = (0, x)$ and $D(1, x) = (1, C(x))$.
This halves the gap, which still exceeds $1/\sqrt n$ for $n = 1 + (N + \ell)(M + 1) \ge N^2$.

\paragraph{Interpretations.}

For a deterministic program with no public inputs, channel capacity equals $\log|\operatorname{im} f|$ by selecting one input per output uniformly~\cite{Smith09,YT10}.
On the dense instances the derivative of $\log r$ on $[1/2, 1]$ lies between $1/\ln2$ and $2/\ln2$.
Hence comparing capacities with promised difference at least $1/\sqrt n$ bits is also $\SZK$-complete on these instances.
For length-preserving maps, $\Delta(f(X), U_n) = 1-r(f)$ because each attained string has mass at least $2^{-n}$.
Neither observation settles unrestricted multiplicative range approximation.

\subsection{Nonadaptive hardness, even at constant gap}\label{sec:parallel}

An entropy gap tells us how far apart the entropies are but gives us no single cutoff that separates them.
We therefore test all integer cutoffs in parallel.
Taking independent copies concentrates the log fiber size tightly enough that the normalized range in each decisive test is close to zero or one.
This leaves room for losses in the reduction to automata in \cref{sec:automata}.

\begin{lemma}\label{lem:extremes}
  For every fixed $0 < d < 1/2$, $\ED$ reduces by a deterministic polynomial-time truth table to distinguishing $r(f) < d$ from $r(f) > 1 - d$.
  All queries have the same input length, which can exceed any fixed minimum.
\end{lemma}

\begin{proof}
  Taking two independent copies of each sampler gives an entropy gap of at least two.
  After padding to a common input length $m \ge 1$, write $H_f = H(f(U_m))$ for either sampler~$f$.
  For each integer $0 \le j < m$ we construct a query whose range is small if $H_f \le j$ and large if $H_f \ge j + 1$.

  For an even integer~$k$, apply \cref{lem:collision} to~$k$ independent copies of~$f$ with prefix length $i = k(m - j - 1/2)$.
  All queries have input length $N = (km)^2 + km$.
  If~$s$ is the size of the fiber containing the random input to the product, then $\log s$ is a sum of~$k$ independent variables in $[0, m]$, each of mean $m - H_f$ by \cref{sec:fibers}.
  Hoeffding's inequality gives
  \[
    \Pr\!\left[\left|\frac{\log s}{k} - (m - H_f)\right| > \frac14\right]
    \le 2e^{-k/(8m^2)}\text.
  \]
  Outside this event, $H_f \le j$ implies $s \ge 2^{i + k/4}$, whereas $H_f \ge j + 1$ implies $s \le 2^{i - k/4}$.
  By \eqref{eq:collision} the normalized range is at most~$\rho$ in the first case and at least $1 - \rho$ in the second, where $\rho = 2e^{-k/(8m^2)} + 2^{-k/4}$.
  Choosing a sufficiently large even constant times $m^2$ for~$k$ ensures $\rho < d$ and the desired minimum length.

  We declare~$f$ to have higher entropy than~$g$ if some cutoff gives the answer \emph{large} for~$f$ and \emph{small} for~$g$.
  If $H_f \ge H_g + 2$, the cutoff $j = \ceil{H_g}$ forces both answers.
  Conversely, such answers imply $H_f > j$ and $H_g < j + 1$, ruling out the reverse gap even if every off-promise answer is adversarial.
\end{proof}

To finish \cref{thm:threshold}, let $\varepsilon_0 < 1$ bound the target gap from above for sufficiently large inputs.
Apply \cref{lem:extremes} with a fixed positive dyadic $d < (1 - \varepsilon_0)/2$ and query lengths~$N$ large enough that the bound holds and $\tau = d2^N$ is integral.
The threshold~$\tau$ separates the two cases since $1 - d > d + \varepsilon_0$.

\paragraph{Relation to earlier work.}

The threshold formulation and its $\AM \cap \coAM$ upper bound appear in~\cite[Def. 3.1, Thm. 3.2]{GLS}.
Parallel hardness is also implicit in earlier results.
Goldreich, Sahai and Vadhan~\cite[Lemma 5.1]{GSV99} reduce~$\ED$ to nonadaptive entropy approximation queries, allowing arbitrary answers in the gap.
One can reduce these queries to Approximate Injectivity~\cite{KRR+20,KRV21,MNRV24}.
For fixed small~$\alpha$ and large~$L$, on one side at most an~$\alpha$ fraction of inputs lie in nonsingleton fibers, and on the other at most an~$\alpha$ fraction lie in fibers of size less than~$L$.
The reciprocal-fiber identity in \cref{sec:fibers} gives $r \ge 1-\alpha$ and $r \le \alpha + 1/L$, respectively.
Choose the separation larger than the desired gap, pass fresh bits through to the output to allow for integer rounding, and reverse the answer bit as needed.
Our direct proof uses the same collision estimate as the many-one comparison result.

\section{Basin Entropy After One Edge Deletion}\label{sec:basins}

\paragraph{Problem.}

We study the effect of deleting one edge on the basin entropy of a Boolean network~\cite{KS07}.
We use the update rule of Stoll, Rougemont and Naef~\cite{SRN07}, who studied whether link deletions increase or decrease this entropy.

Let $A_{ij} \in \{-1, 0, 1\}$ be the weight from~$j$ to~$i$.
Update all bits together.
A positive $(Ax)_i$ sets the bit to one, a negative value clears it, and zero leaves it unchanged.
From a uniform initial state, let $H(G)$ be the entropy of the cycle eventually reached, counting a fixed point as a cycle.
Equivalently, for $M = 2^{|V|}$ initial states partitioned into basins~$S$, we have $H(G) = \log M-M^{-1}\sum_S|S|\log|S|$.
Thus an increase of one bit halves the geometric mean size of the basin containing a starting state, counting each state once.

\begin{theorem}\label{thm:basins}
  Given~$G$ and one positive edge~$e$, distinguish $H(G-e)-H(G) \ge 1$ from $H(G-e)-H(G) \le -1$.
  This is $\SZK$-complete on simple undirected signed graphs, deleting both symmetric entries, and separately on directed graphs acyclic except for loops with at most two incoming nonloop edges per vertex.
  In both reductions every trajectory reaches a fixed point and deletion preserves the entire set of fixed points.
  Thus hardness persists even if only the basin sizes change.
\end{theorem}

\subsection{Membership in SZK and the common reduction}\label{sec:convergence}

Take the lexicographically least state on the eventual cycle as the deterministic output.
Its entropy is exactly $H(G)$.
We can evaluate this map efficiently in both models.

\begin{itemize}
\item In the directed case, once earlier vertices have stabilized, the update is a monotone unary map.
  Even a negative loop gives $[u>0]$ for external integer sum~$u$.
  Each vertex therefore stabilizes within one more step, giving a linear bound by topological order.
\item In the symmetric case set $W = 2A + I$ and $\Phi(x, y) = 2x^\top Wy-\norm{x}_1-\norm{y}_1$.
  Given~$x$, each coefficient of $y_i$ is the odd integer $4(Ax)_i + 2x_i-1$.
  The next state uniquely maximizes $\Phi(x, \cdot )$.
  Symmetry makes the potential on successive pairs strictly increase until $x_{t + 2} = x_t$.
  Its integer range is $O(|V|^2)$, giving a polynomial time bound as well as period at most two.
  Compare~\cite{GO80}.
\end{itemize}

Applying~$\ED$ to the resulting circuits for~$G$ and $G - e$ proves membership.

For hardness we start with~$\ED$ samplers $C_0, C_1$ of common output length $m \ge 1$ and entropy gap at least two.
We want the network to reach a fixed point recording $C_b(s)$ for a uniform seed~$s$, where $b = 1$ when~$e$ is present and $b = 0$ after deletion.
By \cref{sec:fibers} a small probability of failure is harmless if we control the number of possible fixed points.
The challenge is to run the computation once, starting with random bits even at internal vertices.

\subsection{Directed networks}\label{sec:directed}

The initial bits of the internal vertices are random, so their early outputs may be meaningless.
We arrange for one correct value to pass through each gate, followed by zeros.
A memory vertex at each output records that value and retains it after the computation stops.

Give each computational vertex a negative loop so that its update depends only on the external sum~$u$ and equals $[u > 0]$.
One positive edge copies a bit, two positive edges compute OR, and a positive and a negative edge compute $x \setminus y$.
In particular, a source with just a negative loop clears after one update.

Use such sources for the seed and for $m + 10$ independent auxiliary bits.
The OR~$c$ of the auxiliary bits supplies the constant one except with probability $2^{-m-10}$.
A copy gate with the designated edge as its only external input produces the selector~$b$ from~$c$.
We route~$c$ separately to the rest of the circuit, which computes each bit of $C_b(s)$ and its complement.
As in \cref{sec:gates}, we delay signals so that all these outputs occur at the same depth~$D$.

By induction on~$j$, each level-$j$ gate has its intended value at time~$j$ if $c = 1$, and is zero thereafter regardless of~$c$.
Indeed, the gate ignores its initial state and outputs zero once all its predecessors do.

Each memory has no loop and receives a positive edge from its data bit and a negative edge from the complement.
When $c = 1$, their difference at time~$D$ is either $+1$ or $-1$, so the next update overwrites whatever the memory held.
Thereafter the sum is zero and the memory retains its bit.
In both networks the fixed points are exactly the $2^m$ choices of memories with everything else zero.
With $p = 2^{-m-10}$, \cref{sec:fibers} gives error at most $h_2(p) + pm<1/4$.

\subsection{Undirected networks}\label{sec:undirected}

In an undirected network each wire also carries signals backward.
To prevent a gate from reading its successors, we keep them at zero until the gate has computed its value.
A clock enables one layer at a time, and a reset at the first update clears the gates and starts the clock.
We must also supply a uniform seed at time one, even though the reset changes the states of the seed vertices too.

We first specify what the reset and clock must do, then implement them and check what happens if the reset fails.

\paragraph{The computation.}

We arrange a circuit for $C_b(s)$ in layers $1,\ldots,D$ as in \cref{sec:gates}, replacing each wire by a signed undirected edge.
The first layer contains a private copy of each seed bit, a constant one and the selector.
Each seed feeds only its copy gate, and each final output has a positive edge to its own memory vertex.

Let~$K$ be the number of seeds, gates and memories plus three.
Thus even with backward wires the signal inputs at a gate have total absolute value below~$K$.

\paragraph{What the reset must do.}
At time one we want all gates, memories and clock vertices to be off.
To clear them, we connect them by negative edges to a large set~$Z$ of vertices, many of which are likely to start on.
We also need to turn off~$Z$ in that same update so that it does not interfere with the computation.
For this we use a still larger clique with all edges positive, partitioned into two sets $P,Q$.
After the reset the clique should stay on and~$Z$ should stay off.

We use the clique to supply constant signals and to ensure that every nonzero initial state eventually turns on the entire clique.
For the latter purpose each vertex outside the clique gets a positive neighbor in~$P$.

Give each gate, memory and clock vertex one positive edge to~$P$ and one negative edge to~$Q$.
These contributions cancel after reset.
Give the constant and selector gates one additional positive edge each to~$P$.
The edge to the selector is the one we delete to obtain $b = 0$.
Throughout the construction we use distinct neighbors for distinct edges at a vertex.

\paragraph{Why the seed stays uniform.}
The computation needs random input bits at time one, so we must treat the seed vertices differently from the gates.

Each seed has positive edges to its copy gate and a private vertex of~$P$, and negative edges to two private vertices of~$Z$.
The time-one value of each seed depends on those four neighbors and on the seed itself, and these sets of five initial bits are disjoint across seeds.
Complementing all five bits negates the sum and reverses the outcome even in a tie.
Thus the time-one seeds are independent fair bits.
We use this unconditional distribution in the entropy comparison, since conditioning on a successful reset could bias the seeds.
After a successful reset the seeds turn on at time two and stay on, but their copies need only the time-one values.

\paragraph{How the clock enables a layer.}
We want layer~$j$ to read its inputs at time~$j$ and display its result at time $j + 1$.
At every other update after the reset, a contribution of $-K$ to each gate's input sum suffices to force the layer off.

To isolate a single update, we use two consecutive blocks of the clock.
Block~$B_j$ turns on at time $j + 1$ and stays on, so the only time when $B_{j-1}$ is on and $B_j$ is off is time~$j$.
For the first layer we regard the clique as an always-on block~$B_0$ after the reset.

Give each gate in layer~$j$ exactly~$K$ negative neighbors in~$B_j$.
For $j > 1$ also give it~$K$ positive neighbors in $B_{j-1}$ and~$K$ negative neighbors in~$Q$.
For $j = 1$ these last two contributions would cancel, so we omit both.
Writing $a_j(t) = [t \ge j + 1]$ for the state of block~$B_j$ at time $t \ge 1$, we obtain the desired sum
\[
  -K + K a_{j-1}(t)-K a_j(t) =
  \begin{cases}0&t = j, \\-K&t\ne j.\end{cases}
\]
At time~$j$ the gates of layer~$j$ and their successors are still off.
Thus no signal arrives from a successor, and a tie at a gate leaves it at zero.
Layer one reads the time-one seed bits and the constant and selector signals from the clique.
Each subsequent layer reads the preceding layer just as it displays its result.
By induction, layer~$j$ displays its result at time $j + 1$ and is off at every other time after reset.
The memories copy the final layer at time $D + 2$ and retain their bits by ties.

\paragraph{Building the clock.}
Each block must copy its predecessor despite signals from its successor and the gates.
We make successive blocks smaller so that a fixed number of negative inputs can outweigh the successor without outweighing the predecessor.

Let $M_j = (D + 1 - j)(2K + 1)$ for $0 \le j \le D + 1$.
For $1 \le j \le D$, make $B_j$ a block of~$M_j$ vertices and join consecutive blocks by all positive edges.
The value $M_{D+1} = 0$ accounts for the absence of a successor at the last block.
Each vertex of~$B_1$ gets $M_0$ additional positive neighbors in~$P$, so the first block turns on at time two.

For $j \ge 2$, give each vertex of~$B_j$ another $M_{j+1} + K$ negative neighbors in~$Q$.
When its predecessor is off, these negative inputs dominate even if the entire successor is on, since the gates contribute less than~$K$ in magnitude.
When its predecessor is on, the $M_{j-1} > M_{j+1} + 2K$ positive inputs outweigh both the inhibition and the gates.
Thus the blocks turn on one per step after a successful reset.
Even if they start in arbitrary states, once the clique stays on and~$Z$ stays off, each block in turn is forced on permanently.

\paragraph{Building the reset.}

It remains to start the clock and clear the computation with high probability.
We make~$Z$ large enough to suppress all gates, memories and clock vertices at the first update, and the clique large enough to suppress~$Z$ thereafter.

Let~$q$ count the seed, gate, memory and clock vertices together with all their requested edges to the clique before deletion.
Let $r = 256q$, $|Z| = r$ and $|P| = |Q| = 8r$.
Join every~$Z$ vertex negatively to all gates, memories, clock vertices and all of~$Q$, and positively to one vertex in~$P$.
Keep the specified seed edges.
There are no edges inside~$Z$.
All sizes are polynomial.

If at least a quarter of each of $P, Q, Z$ starts on, the clique turns on because each member has at most $r + q$ outside neighbors.
Active~$Q$ vertices force~$Z$ off.
At least $r/4$ active reset vertices dominate every potential positive input at a gate, memory or clock.
Thus the reset succeeds, and the clique and~$Z$ retain their new values.
By Hoeffding's inequality and a union bound, the probability of failure is at most $p = 3e^{-r/8}$.

\paragraph{All attractors.}

The all-zero state is fixed.
From any other state, at least one vertex of~$P$ is on within one step, since every outside vertex has a positive neighbor there and all edges incident to~$P$ are positive.
That vertex stays on, so all of~$P$ and then all of~$Q$ turn on, forcing~$Z$ off.
Once the clock blocks stay on, every gate stays off, so the memories retain their values.
The seeds also stay on because their positive clique neighbors are on and~$Z$ is off.

Conversely, with these permanent states outside the memories, every memory string gives a fixed point.
Thus both networks have the same $2^m + 1$ attractors.
To compare entropies, use the time-one seeds~$s$ to define the ideal fixed point with memory $C_b(s)$, whether or not the reset succeeds.
These seeds are uniform, and the actual fixed point agrees with the ideal one whenever the reset succeeds.
By \cref{sec:fibers} the entropy error on each side is at most $h_2(p) + p(m + 1) < 1/4$.
Thus the original two-bit entropy gap leaves more than the required one bit after deletion.

\section{Reconstruction and Counting in Graphs}\label{sec:leaves}

\paragraph{Unique-neighbor dynamics.}

In a connected simple undirected graph with nonempty leaf set~$L$, initially light an arbitrary subset of~$L$.
At each synchronous step replace the lit set~$S$ by the vertices with exactly one neighbor in~$S$~\cite{Ras03}.
A vertex's own state plays no role.
Write $\ell = |L|$.
Let $F_G$ map the initial leaf bits to the entire state after $R = \max_v\operatorname{dist}(v, L)$ rounds, the earliest time by which a signal from some leaf could have reached each vertex.

\begin{theorem}\label{thm:leaves}
  Even on bipartite graphs of maximum degree five, the following problems are $\SZK$-complete under many-one reductions for the first two and nonadaptive reductions for the third.

  \begin{itemize}
  \item \textbf{Leaf reconstruction.} Given just~$G$, distinguish $e(F_G) \le 1/10$ from $e(F_G) \ge 2/5$.
    This is the expected fraction of initial leaf states misidentified by an optimal decoder.
  \item \textbf{Configuration count comparison.} Given two such graphs with the same~$\ell$, decide which has more distinct states at its observation time, with additive gap $2^\ell/\sqrt\ell$.
    Hardness holds with both counts at least $2^{\ell-1}$.
  \item \textbf{One configuration count.} Use one graph, a threshold and the promises of \cref{thm:threshold} with $n = \ell$.
  \end{itemize}
\end{theorem}

Membership follows by building the observation circuit.
For hardness we must erase all intermediate information before the observation time.
Any surviving copy of an initial bit could change both the recovery error and the number of observed states.
The exactly-one rule itself gives us a way to prevent this.
If we send a signal to two identical copies of a gate, the two copies can both read it, but their simultaneous return signals cannot light the sender.

\begin{lemma}\label{lem:graph}
  Given a circuit~$H$ with $a \ge 1$ inputs and $d \ge 1$ outputs, we can construct in polynomial time a connected bipartite graph of maximum degree five with exactly~$a$ leaves.
  On leaf input~$x$, the state at time~$R$ is zero outside~$d$ designated pairs of vertices, each displaying one bit of $H(x) \oplus H(0)$.
\end{lemma}

\begin{proof}
  \begin{enumerate}
  \item \textbf{Make zero stay zero.} Compute the shifted function using \cref{sec:gates} and the zero-preserving conversion of~\cite[Section~3.2]{latticeCS}.
    Take $c = \bigvee_i x_i$ as the constant one.
    For nonzero inputs this works literally, and at zero every gate and every desired output is zero.
    The exactly-one rule gives copy on one input, XOR on two, and $p \setminus q$ on $p, q, q$.
    Use $p \lor q = p \oplus (q \setminus p)$.
    Build the OR for~$c$ by this same identity.
  \item \textbf{Connect and level.} Form $c \oplus c$ and XOR it into each output with a final binary gate.
    This connects all inputs and outputs even when~$H$ ignores inputs.
    Delete unused gates.
    Limit fan-out to two by copy trees, counting repeated operands as separate uses.
    Insert copies to put all wires between successive levels and all final XORs at the common last level.
  \item \textbf{Suppress backward signals.} Put each leaf at level zero, its private buffer at level one and a pair copying the buffer at level two.
    Replace every later gate by two vertices.
    For each use of a signal, assign a distinct member of its pair and connect that member to \textbf{both} vertices of the successor pair.
    Thus repeated operands come from distinct vertices.
    For every unary pair, including those at level two, add a vertex at the next level adjacent only to both members.
    This prevents unintended leaves and never sends a signal.
  \item \textbf{Check the geometry.} A buffer has degree three, a unary vertex at most four, a binary vertex at most four, a ternary vertex at most five.
    The extra vertices have degree two.
    Only the original leaves have degree one.
    Consecutive levels give bipartiteness.
    Every vertex above level zero has an earlier neighbor, so its level is exactly its distance to~$L$.
    The extra vertices cannot extend past the last level because the final gates are binary.
    Hence the last level is~$R$.
  \item \textbf{Check the timing.} At time one only buffers can be lit.
    At time two the leaves and level-two pairs carry their input bits.
    On the next update each buffer sees zero or three lit neighbors, killing the echo.
    Only level three can now be lit, carrying the correct values.
    Inductively, if just level~$t$ can be lit, each earlier neighbor sees active successors only in complete pairs.
    The next gate pairs see their intended inputs, and the extra vertices see zero or two.
    Thus only level $t + 1$ can be lit.
  \end{enumerate}
\end{proof}

The observed state is an injective relabeling of the output on exactly the original inputs.
Thus \cref{thm:recovery,thm:range,thm:threshold} give all three hardness results, including the density guarantee.

\paragraph{Directed boundary.}

In the directed version we start at the sources of a DAG, count lit predecessors and observe after as many rounds as the length of a longest path.
There are no backward signals to suppress.
The layered construction therefore works directly at indegree three, using separate copies for repeated operands.
The sources clear at the first step, so only the final layer can be lit at the observation time.

At indegree at most two, the exactly-one rule computes only linear functions over~$\F_2$.
If~$M$ is the matrix of the resulting observation, the number of configurations is $2^{\operatorname{rank} M}$.
We can also compute the reconstruction error exactly.
Bit~$i$ is recoverable if its unit vector belongs to the row span of~$M$.
Otherwise some kernel vector flips bit~$i$, pairing the inputs within every fiber and giving error $1/2$.

\section{Common Factors and Distinct Roots}\label{sec:roots}

Consider a triangular system of equations
\[
  X_i^2 = q_i(X_1, \ldots, X_{i-1})^2 \qquad (1 \le i \le n)\text,
\]
where the input is a nonempty explicit list~$q$ of rational polynomials of total degree at most two.
We can generate a solution by choosing a sign at each step and taking $x_i = \pm q_i(x_1, \ldots, x_{i-1})$.
How many distinct values can the last coordinate take?
For two systems of the same size, how many sign strings for the first can we pair with distinct sign strings for the second so that the last coordinates agree?

A single univariate polynomial captures both questions.
Its roots are the possible last coordinates, each occurring once per sign string that gives rise to it.
In particular, both choices count even at a step where $q_i$ vanishes.
To state the problems algebraically, let
\[
  \mathcal A_q = \Q[X_1, \ldots, X_n]/(X_i^2 - q_i^2 : 1 \le i \le n)\text,
  \qquad P_q(T) = \det(TI - M_{X_n})\text,
\]
where $M_{X_n}$ acts on~$\mathcal A_q$ by multiplication by~$X_n$.
Successive division by the monic quadratics gives a basis of squarefree monomials, so $\deg P_q = 2^n$.
We justify the description of the roots in \cref{sec:multiplicities}.

\begin{theorem}\label{thm:roots}
  The following problems are $\SZK$-complete, with nonadaptive reductions for the third.
  Use equal lengths~$n$ for two-list questions.

  \begin{itemize}
  \item \textbf{Common factor degree.} Distinguish $\deg\gcd(P_q, P_{q'})/2^n \le 1/5$ from $\ge 4/5$, with the smaller value YES.
  \item \textbf{Distinct root comparison.} Decide which polynomial has more distinct roots, with count gap at least $2^n/\sqrt n$.
    Equivalently compare the degrees of the squarefree parts $P_q/\gcd(P_q, P_q')$, where the prime on the polynomial denotes differentiation.
    Both counts may be required to be at least $2^{n-1}$.
  \item \textbf{One distinct root count.} The single-threshold promise of \cref{thm:threshold} with the number of distinct roots in place of image size gives nonadaptive completeness.
  \end{itemize}

  Hardness in all three holds with $\mathcal A_q\cong\Q^{2^n}$, polynomial bit lengths for every intermediate branch value, and only the following four forms, allowing coincident earlier variables.
  \begin{equation}\label{eq:forms}
    1, \qquad 2 + X, \qquad (14-X^2-Y^2)/4, \qquad 32Z + 7 + X + Y\text.
  \end{equation}
\end{theorem}

\subsection{Why the same polynomial gives two statistics}\label{sec:multiplicities}

For signs $\sigma \in \{-1, 1\}^n$ evaluate $x_i = \sigma_i q_i(x_1, \ldots, x_{i-1})$ in order and let $f_q(\sigma) = x_n$.
Then
\[
  P_q(T) = \prod_\sigma(T-f_q(\sigma)), \qquad
  2^{-n}\deg\gcd(P_q, P_{q'}) = 1-\Delta(p_{f_q}, p_{f_{q'}})\text.
\]
The product formula is an instance of the characteristic polynomial identity for multiplication in a finite quotient algebra~\cite[Eq. (1.2)]{Cox20}.
Here a direct argument also explains why sign strings count multiplicities.
Each extension of the preceding algebra~$B$ is free on $1, X_i$.
The ideal $B(X_i-q_i)$ is a copy of~$B$ where $X_i$ acts as $-q_i$.
The quotient is a copy where it acts as $q_i$.
Multiplication by any polynomial is block triangular with the two substituted multiplications on its diagonal.
Iterating this factorization gives the product formula even when the branches coincide.
At each common root the GCD retains the smaller multiplicity, exactly the number of sign strings we can match at that output~\cite[Section~1.2]{latticeCS}.
Dividing the degree by $2^n$ therefore gives the overlap of the two laws from \cref{sec:fibers}.
Forgetting multiplicities instead gives normalized distinct root count $r(f_q)$.

\subsection{Membership for arbitrary lists}\label{sec:residues}

Repeated squaring can produce values with exponentially many bits, but we only need to tell distinct values apart.
We clear denominators and compute residues modulo a few randomly chosen integers.
By including the moduli in the observation, we can analyze the encoding for each fixed choice of moduli and then average.

Let $s \ge 2$ be the total explicit bit length,~$D$ the product of all coefficient denominators on both sides and $e_i = 2^i-1$.
The scaled $z_i = D^{e_i}x_i$ is integral.
Before applying the sign, each term $c\prod X_j^{\alpha_j}$ contributes
\[
  (Dc)D^{e_i-1-\sum\alpha_j e_j}\prod z_j^{\alpha_j}\text.
\]
The exponent is nonnegative by degree two and has $O(n)$ bits.
Evaluate modulo any integer by repeated squaring.
The common scaling of the final coordinate preserves equality across lists.

We would like one modulus to separate \emph{all} distinct final values, even across the two lists.
A prime can fail only if it divides some nonzero difference of scaled values.
To bound the number of such primes, let $h_i = \log\max(1, |x_1|, \ldots, |x_i|)$.
We have $h_0 = 0$ and $h_i \le 2h_{i-1} + 3s$ since there are at most $2^{2s}$ terms with coefficients of magnitude at most $2^s$.
Thus $\log\max(1, |z_n|) \le 4s2^n$, so a nonzero difference has at most $5s2^n$ distinct prime factors.
There are at most $2^{2n + 1}$ pairs of sign strings across the two lists combined, giving at most $10s2^{3s}$ bad primes.

There are enough primes of polynomial bit length that we can find a separating modulus simply by trying random integers.
Let $L = 6s + 10$ and $M = 2^L$.
The number $\pi(M)$ of primes up to~$M$ is at least $M/(2L)$, since $2^M/(M + 1) \le \binom{M}{M/2} \le M^{\pi(M)}$.
In the factorial valuation formula each prime power contributes at most one to the exponent, so each prime contributes a factor at most~$M$.
The bad count is at most $M/(4L)$.
A uniform integer in $[1, M]$ therefore has probability at least $1/(4L)$ of being a separating prime.

Take $4L\ceil{\log(1/\eta)}$ independent moduli as additional uniform input bits in blocks of length~$L$, adding one to each block's integer.
Output the list and all residues.
With probability at least $1-\eta$ this recoding is injective on the joint support.
No primality testing is needed.
The averaging identities in \cref{sec:fibers} show that both the distance and each normalized count decrease by at most~$\eta$.
Take $\eta = 1/100$ for the GCD reduction to~$\SD$, or at most one eighth of a known gap for the range reductions to~$\ED$.
For a single count we multiply the integer threshold by the number of possible modulus lists, keeping the normalized threshold unchanged.
Since the normalized count can only decrease, \cref{thm:threshold} applies with a gap reduced by at most~$\eta$.

\subsection{One four-form construction for both hardness proofs}\label{sec:forms}

Each variable we introduce to simulate a gate brings a fresh random sign.
If we discard these signs, even a circuit with distinct outputs on every input might give very few distinct roots relative to the degree.
Yet revealing the intermediate gate values could distinguish inputs that the circuit maps to the same output.
We resolve both problems by recording each wire together with its complement in a way that preserves the randomness of their signs but hides the bit they encode.

Start with~$f$ on $m \ge 1$ inputs and $w \ge 1$ outputs.
Use NOR gates.
For a pair of circuits we equalize input and output lengths as in \cref{sec:conventions} and add unused NOR gates until the two gate counts agree.

\begin{enumerate}
\item \textbf{Evaluate.} Take~$m$ signs $s = \pm 1$, positive for true.
  Each converted input $\pm (2 + s)$ has magnitude 1 for false or 3 for true.
  For earlier wires $u, v$ the third form in \eqref{eq:forms} has values $3, 1, -1$ before its new sign when zero, one, two operands are true.
  Its magnitude encodes NOR.
  Call the~$k$ converted inputs and gate outputs the private wires.
  Conditional on the seed, their signs are independent and fair since subsequent gate magnitudes use only squares.
\item \textbf{Hide private values while retaining randomness.} For each private~$u$ introduce a new signed complement~$v$ by applying the third form to $u, u$.
  The two magnitudes are $\{1, 3\}$ in some order.
  The digit $7 + u + v$ is uniform on $\{3, 5, 9, 11\}$ independently of that order.
  These~$k$ digits are jointly uniform conditional on every seed.
  The complement wires are auxiliary, with no recursion.
\item \textbf{Reveal just the desired output.} For each output reference~$u$ take a fresh signed complement~$t$.
  The digit $7 + t + t$ lies in $\{1, 13\}$ if the original output is false and $\{5, 9\}$ if true.
  It gives one independent fair sign and the output bit, even for repeated outputs.
\item \textbf{Pack reversibly.} Start with $z_0 = \pm 1$.
  For each private digit, then each public digit, use $z' = \pm (32z + d)$, one instance of the fourth form.
  Since $0<d<16$, reduction modulo 32 reveals the outer sign and the digit, then recovers~$z$.
  The final integer encodes everything in these digits, the initial sign and all packing signs.
  Every intermediate value is nonzero with $O(n)$ bits, so each stage splits into two distinct factors over each copy of $\Q$.
\end{enumerate}

There are $n = m + 3k + 1 + 2w$ variables.
Counting the private digits, public signs, initial sign and packing signs gives $2k + w + 1 + (k + w) = n-m$.
Hence the final law is a common injective encoding of $(f(U_m), U_{n-m})$ with independent uniforms.
The decoded tag need not be a fixed permutation of the auxiliary signs.
What matters is that its conditional law is uniform for every seed.

By \cref{sec:fibers} the encoding preserves statistical distance, so polarized $\SD$ gives hardness for the GCD problem.
It also preserves normalized range size exactly.
For distinct roots we apply \cref{thm:range}, since $n \ge m$ only weakens the required normalized gap.
For a single threshold we multiply the integer threshold of each query by $2^{n-m}$.
The near-zero and near-one bounds of \cref{lem:extremes} still apply at the larger dimension.

\paragraph{A larger overlap gap.}

The polarization bound from~\cite[Lemma B.1]{latticeCS} also gives hardness for normalized GCD degree at most $1/8$ versus at least $1-2^{-\ceil{n^\rho}}$ for any fixed $0<\rho<1$.
Indeed, with source length~$s$ and polarization parameter~$k$, the two statistical distances are at least $7/8$ and at most $2^{-k}$.
The construction adds only linearly many variables in the circuit size, so $n = O(sk\,\polylog(k))$.
Taking $k = s^a$ for an integer $a>\rho/(1-\rho)$ ensures $n^\rho = o(k)$.
The same membership proof applies.

\section{Voting and Greedy Maximum Coverage}\label{sec:voting}

A greedy election makes a sequence of choices, but the final committee records only who won.
Once two candidates have both won seats, the committee gives no indication of which won first.
We exploit this loss of order to hide all the intermediate steps of a computation.

\paragraph{Rule.}

Each voter approves a subset of the candidates.
A voter is represented as soon as a candidate they approve wins a seat.
Starting with the empty committee, we fill each of~$k$ seats by electing an unelected candidate with the most approvals among the voters still unrepresented.
This is sequential approval-based Chamberlin–Courant, equivalently greedy maximum coverage.
A possible winning committee is one obtained by some resolution of ties.
Janeczko and Faliszewski~\cite{JF23} study the problem of counting these committees exactly.

\begin{theorem}\label{thm:voting}
  For this rule we obtain the following completeness results.

  \begin{enumerate}
  \item Under fresh uniform tie breaking, let~$H$ be the entropy of the committee.
    Given two elections differing only in \textbf{one voter's switch from one singleton ballot to another}, decide whether the change in~$H$ is at least one bit or at most minus one bit.
    This is $\SZK$-complete even when each voter approves at most two candidates and the set of possible committees is identical in the two elections.
    The same theorem holds for drawing a single uniform priority order and using it throughout.
  \item Suppose along every path the first~$n$ seats each have exactly two tied leaders and all remaining choices are unique.
    Given two elections with the same~$n$, compare the numbers of distinct possible winning committees with gap $2^n/\sqrt n$.
    This is many-one $\SZK$-complete even with ballots of size at most two.
    One threshold under the same tie promise has the nonadaptive completeness of \cref{thm:threshold}.
    The binary-choice promise provides the normalizing count $2^n$.
  \item An alternative without any tie promise uses a fixed polynomial-time deterministic tie rule and~$n$ uncertain voters, each with two specified possible singleton ballots.
    Compare the numbers of committees attainable by completing these ballots, with the same gap.
    Alternatively, distinguish the two error bounds of \cref{thm:recovery} for recovering the choices from the committee, averaging over all completions.
    Both are many-one complete.
  \end{enumerate}
\end{theorem}

\paragraph{Membership.}

For the entropy question we simulate the election with either fresh random choices or one random priority permutation.
Capping rejection in the uniform integer draws gives any desired inverse-polynomial accuracy.
Since one bit per candidate specifies the committee, \cref{sec:fibers} lets us keep the entropy error below $1/8$ on each side.
Two independent copies then suffice for~$\ED$.

Under the binary tie promise, the~$n$ input bits of a circuit can specify the successive tie decisions, listing each pair in candidate order.
Every path is attainable even with a single priority order, by ranking its winners in selection order ahead of all other candidates.
With uncertain ballots, the input bits instead specify the voters' choices.
Thus \cref{thm:recovery,thm:range,thm:threshold} apply directly to the resulting maps from bits to committees.

\subsection{Exact realization by two-candidate ballots}\label{sec:ballots}

To compute a bit we let two candidates compete for a seat.
If we later elect the loser as well, the final committee reveals nothing about which candidate won first.
We reserve this second seat for every bit except the output bits.

\begin{lemma}\label{lem:ballots}
  Given a circuit~$f$ on $n \ge 1$ inputs with $w \ge 1$ outputs, we can construct in polynomial time an election with ballots of size at most two.
  The first~$n$ seats are decided by ties within disjoint candidate pairs, giving the input~$x$.
  All subsequent choices are strict, and the committee consists of a fixed set and one candidate from each of~$w$ pairs recording $f(x)$.

  For any subset of the inputs, we may replace each corresponding tie by a strict choice determined by one voter's singleton ballot.
  Each such voter controls one bit, and changing these ballots leaves the fixed set and output pairs unchanged.
\end{lemma}

\begin{proof}
  We use three kinds of ballots.
  Ballots approving both members of a pair determine when that pair competes.
  Ballots linking different pairs carry the signals between gates, and singleton ballots adjust the scores so that the right candidate wins.

  Write~$f$ as a circuit of NOR gates, allowing repeated operands and building constants from an input.
  Number the bits in computation order from $1$ to~$h$, starting with the inputs and ending with~$w$ dedicated output gates, using double negation to copy outputs as needed.
  Bit~$i$ has candidates $(i, 0)$ and $(i, 1)$.
  We call the input and internal pairs \emph{hidden} because both members eventually win seats.

  \begin{itemize}
  \item \textbf{Wire ballots.} For every occurrence of operand~$j$ of NOR gate~$i$, create two voters approving exactly $(j, 1)$ and $(i, 1)$.
    Once pair~$j$ has made its choice, these two votes disappear from the score of $(i, 1)$ precisely when that input bit is true.
  \item \textbf{Scores.} Let~$W$ be the total number of wire ballots and $D = W + 10$.
    Give hidden pair~$i$ a baseline $B_i = (i + 1)D$ and each output pair the lower baseline $B_i = D$.
    Counting all incident wire ballots, add enough singleton ballots to bring each candidate's initial score to~$B_i$.
    This is possible since $B_i > W$.
    Give candidate $(i, 1)$ of each NOR gate one extra vote, so that losing even one pair of wire ballots reverses its lead.
    For an input controlled by a voter, that voter's singleton ballot similarly gives the preferred candidate a one-vote lead.
  \item \textbf{Order.} Give pair~$i$ another $S_i = (h-i + 1)(h + 4)D$ voters approving just both its members.
    These votes vanish after its first selection.
    The spacing between successive $S_i$ exceeds every candidate's score from all other ballots combined.
    Thus the first~$h$ seats go to one member of each pair in order.
    The two input candidates tie unless a voter's singleton ballot breaks the tie.

    At gate~$i$ all outgoing wire ballots still count, since no later pair has won a seat.
    Each true input occurrence has removed two votes from $(i, 1)$.
    Thus with~$t$ true input occurrences the score difference in favor of $(i, 1)$ is $1 - 2t$, positive exactly when the NOR gate outputs one.
  \item \textbf{Erase the computation.} After one selection per pair, each leftover score lies in $[B_i-W, B_i + 1]$.
    These intervals are disjoint for distinct hidden pairs and all lie above the output intervals.
    This remains true as scores decrease.
    Fill exactly $h-w$ more seats, for a total of $2h-w$.
    All hidden candidates now belong to the committee, and the visible choices are precisely the~$w$ outputs.
    The extra seats are filled without ties.
    All multiplicities are polynomial even as explicit voter lists.
  \end{itemize}
\end{proof}

In the coverage formulation voters are elements and candidates are sets, so each element lies in at most two sets.

\subsection{Consequences}\label{sec:committees}

The fixed part of the committee carries no information, so \cref{lem:ballots} preserves the fibers of the circuit exactly.
We obtain the reconstruction and counting results from \cref{thm:recovery,thm:range,thm:threshold}.

For the entropy question we start with two $\ED$ samplers $C_0, C_1$ of common output length~$w$ and entropy gap at least two.
One voter's ballot determines which sampler acts on the common seed~$s$.
The selector is hidden in the final committee, but the two samplers might have different ranges and hence different sets of possible committees.
To make every $w$-bit string possible in both elections, we substitute a fresh uniform $w$-bit string for the sampler output whenever a separate block of $w + 10$ input bits is all zero.
The resulting change in each entropy is below $1/4$ by \cref{sec:fibers}, so the initial two-bit gap suffices.
This argument works for both tie rules because the relative priorities within disjoint pairs are independent fair bits under a uniform permutation.

\section{Minimal Automata for Finite Languages}\label{sec:automata}

Reading a prefix of a word leaves a deterministic automaton in a state that determines which suffixes it accepts.
For a language of words of one length, long prefixes leave few suffixes to check.
We exploit this fact twice, first to estimate the number of states and then to make that number reflect a circuit's range size.

\begin{theorem}\label{thm:automata}
  The input consists of two explicitly layered alternating finite automata over $\bit$, each accepting only words of the same length~$N$.
  Every state is existential or universal with at most two successors per letter, all in the next layer.
  Use accepting and rejecting states at the last layer and require exactly~$N$ letters.
  Decide which language has a larger \textbf{minimal complete deterministic finite automaton}, promised a difference at least $2^N/N^{3/2}$ in state count.
  This is many-one $\SZK$-complete.
\end{theorem}

As usual for alternating automata~\cite{CKS81}, an existential state accepts if any successor accepts, and a universal state accepts if all do.
With one successor either type simply copies its answer.
We measure the state complexity of the finite language~\cite{CH04}.

\subsection{Membership in SZK by counting residuals}\label{sec:residuals}

For $L \subseteq \bit^N$, the \emph{residual} after reading a prefix~$u$ is the set $u^{-1}L = \set{v : uv \in L}$ of accepting continuations.
By Myhill--Nerode the minimum state count $D(L)$ is the number of distinct residuals, including the empty one for the sink.
We would like to count them as the outputs of a circuit that maps each prefix to its residual.
The difficulty is that even one residual can have exponential size.

Fortunately, only short prefixes pose this difficulty, and there are too few of them to affect the comparison appreciably.
Let $\ell = \ceil{\log(N^2)}$.
For prefixes of lengths $N - \ell$ through~$N$, we can tabulate each residual by testing at most $2^\ell \le 2N^2$ continuations, evaluating the automaton backward on each word.
There are fewer than $2^{N - \ell} \le 2^N/N^2$ shorter prefixes.

We encode each prefix~$u$ by the $(N + 1)$-bit string $0^{N - |u|}1u$.
For a long prefix with nonempty residual, the circuit outputs the prefix length and the padded truth table of the residual.
The length distinguishes nonempty residuals at different depths, since their words have different lengths.
All other inputs, including the unused all-zero string, give a common sink symbol.
Thus the circuit's range size underestimates $D(L)$ by at most $2^N/N^2$.

For sufficiently large~$N$, at least half the promised gap survives, giving a normalized range gap of at least $1/(4N^{3/2})$.
Membership follows from \cref{thm:range}.
The same circuit works for a single threshold with additive slack $\epsilon 2^N/N$ for any fixed $\epsilon > 0$.
Keeping the threshold unchanged leaves normalized slack at least $\epsilon/(4N)$ for large~$N$, so \cref{thm:threshold} applies.
For the finitely many smaller lengths we enumerate all residuals directly.

\subsection{Hardness with an exact formula}\label{sec:addresses}

Given a circuit~$f$, we want the number of distinct residuals at just one depth to depend on the size of its range.
The basic idea is to read an input~$x$ and then use the suffix as an address into $f(x)$.
If the output length is a power of two, the truth table of the residual after~$x$ is then precisely $f(x)$.

There are two ways in which this idea could also affect the count at other depths.
Two prefixes might already become indistinguishable before we finish reading~$x$, or two different outputs might become indistinguishable partway through the address.
We insert a selector bit just before the address that lets us read~$x$ itself instead of $f(x)$.
This keeps all earlier prefixes distinct.
We also supply enough freely chosen bits to realize every possible residual once the first address bit has been read.

Take the length-preserving $m$-bit circuits of \cref{thm:range}.
Choose $n = 2^\ell-1$ sufficiently large that $n \ge 64m$ and there is room for the automaton below, with $N = n + \ell$.
Use a common polynomial bound for both instances.
Split the $n$-bit prefix in reading order as $(z, x, b)$ with $|x| = m$ and one bit~$b$.
The last~$\ell$ bits address a position in the following vector of length $2^\ell = n + 1$, starting at address zero and reading the most significant address bit first.
\begin{equation}\label{eq:address}
  (1, \ b, \ z, \ \text{if }b = 1\text{ then }x\text{ else }f(x))\text.
\end{equation}
The automaton accepts exactly when the addressed bit is one.

\paragraph{Explicit implementation.}

The long block~$z$ serves a second purpose.
While reading it, the automaton can work backward through the gates of~$f$ until it reaches tests on the input bits, which have yet to arrive.
We also need to accept addresses pointing to a one in~$z$ itself.
At the first bit of~$z$ we branch existentially into two computations.

\begin{itemize}
\item The first scans the remaining~$z$ positions.
  At each one-bit it may guess this position and check that the final address names it.
  The other option continues scanning.
  If no position was chosen, reject.
  Position and address tests use deterministic chains.
\item The second remembers the first bit by its choice of state.
  It handles the first~$z$ position and every address outside the~$z$ block.
  Its predicate is the OR over these addresses of address equality AND the indicated bit.
  It depends only on the remembered bit and the future~$x$,~$b$ and address bits.
  Use a fan-in-two AND/OR computation with negations pushed to literals by computing both polarities of each gate.
  During the remaining~$z$ symbols, consume one ignored symbol per layer starting from the output gate, branching universally at ANDs and existentially at ORs.
  Shared gates give shared states.
  Insert copies for timing.
  Literal states scan to their prescribed future positions and test a bit or its complement.
\end{itemize}

The depth needed for the second branch is $O(|f| + m + \ell)$, where $|f|$ is circuit size, while $|z| = 2^\ell-2-m$.
Doubling $2^\ell$ until it suffices preserves polynomial size.
The automata have explicit binary transitions with no formulas in their input representation.

\paragraph{State count.}

For every depth $t<n$ all $2^t$ residuals are nonempty and distinct.
Complete two different prefixes the same way with $b = 1$.
Different~$z$ or~$x$ bits then differ at some common address.
At depth~$n$ the first bit ensures nonemptiness and the selector separates the two types of vector.
There are $2^{n-m-1}(2^m + |\operatorname{im} f|)$ possibilities.
At depth $n + 1$ the second half of \eqref{eq:address} can be arbitrary because with $b = 1$ all its positions are free $z, x$ bits.
Thus at every later depth every residual truth table of the appropriate length occurs, including zero.
Counting the empty residual only once gives exactly
\begin{equation}\label{eq:states}
  D(L_f) = 2^n + 2^{n-m-1}(2^m + |\operatorname{im}f|)
  + \sum_{i = 0}^{\ell-1}(2^{2^i}-1)\text.
\end{equation}
The first term includes the sink.
For circuits~$f$ and~$g$, the absolute difference in state counts is $2^{n-1}|r(f)-r(g)| \ge 2^{n-1}/\sqrt m>2^N/N^{3/2}$.
The final inequality uses $2^\ell = n + 1$ and $n \ge 64m$.
This proves hardness for the whole minimal DFA.

\paragraph{A single state-count threshold.}

We also obtain nonadaptive completeness for distinguishing $D \le T$ from $D>T + 2^N/(8N)$.
For hardness, apply \cref{lem:extremes} with $d = 1/8$ and make each query length preserving by \cref{lem:compress} with $\ell = 0$.
Since $r - r^2/2$ increases on $[0, 1]$, the small range stays below $1/8$ and the large one exceeds $63/128$.
In \eqref{eq:states} the only term depending on the circuit is $2^{n-1}r(f)$.
Substituting $1/8$ for $r(f)$ gives an integer threshold~$T$, and the large case exceeds it by more than $(63/128 - 1/8)2^{n-1} > 2^N/(8N)$.

\section{Seed Recovery in Bootstrap Percolation}\label{sec:bootstrap}

In bootstrap percolation~\cite{Boot15}, a set of active vertices grows as more vertices acquire enough active neighbors.
If the process activates the entire graph, the final state tells us nothing about where it began.
How much could we have recovered just one round earlier?

\begin{theorem}\label{thm:bootstrap}
  The input is a connected simple undirected graph and a specified candidate set of even size $\ell \ge 2$.
  The initial active set is a uniformly random $\ell/2$-subset of the candidates.
  Each round, active vertices remain active and every vertex with at least two active neighbors becomes active.
  Observe the entire active set one step before it stabilizes, taking the initial set if already stable.
  Distinguish optimal normalized Hamming loss at most $1/10$ from at least $2/5$ for reconstructing the candidate bits.
  This is $\SZK$-complete even when every eligible starting set activates the whole graph in exactly the same number of rounds.
  Neither a time nor any vertex thresholds are supplied.
\end{theorem}

The obstacle to simulating a circuit here is that active vertices never turn off.
In \cref{sec:leaves} we erased intermediate values by turning the internal gates off.
Here we erase them by turning the internal gates on, just in time for the penultimate observation.

\paragraph{Membership.}

By symmetry each candidate bit is fair, so by \cref{lem:bit-test} we need only sample the observation with one bit fixed.
For the remaining $\ell - 1$ bits we draw fair strings until one has the required weight.
This central binomial event has probability at least $1/\ell$, so stopping after $4\ell$ trials and returning a fixed observation on failure incurs error below $1/32$.
Simulation takes at most $|V|$ rounds of strict growth.

\subsection{A hard observation on the balanced slice}\label{sec:slice}

The candidate bits form a \emph{balanced} string, with exactly half its bits set to one.
We want to mask most of this string with a hidden bit~$b$ and reveal the output of sampler~$C_b$, as in \cref{thm:recovery}.
The difficulty is that once we reveal a prefix of the masked string, its suffix must have a particular weight to preserve balance.
We can still extract independent fair bits from them because swapping the two bits of any pair preserves their total weight.

Let $C_0, C_1$ be polarized~$\SD$ samplers on $m \ge 1$ bits, with distance~$\delta$.
For $q = 128m$ and $\ell = 40q$, let~$X$ be uniform among balanced strings of length~$\ell$.
Let $b = X_1$ and $Z = X \oplus b^\ell$.
Each possible~$Z$ arises from exactly two equally likely strings, namely~$Z$ and its complement.
Thus~$b$ is fair and independent of~$Z$.

We reveal the first $38q$ bits of~$Z$ and group the remaining $2q$ bits into pairs.
Each pair of the form $01$ or $10$ supplies its first bit.
If we obtain at least~$m$ bits this way, we use the first~$m$ as the seed~$s$ and reveal $C_b(s)$.
Otherwise we report failure along with the prefix.

Even given the displayed prefix and the sum of each pair, we can swap the two bits of any unequal pair independently.
All resulting strings are equally likely, so on success the seed is uniform and independent of the prefix and~$b$.
On failure the prefix and the failure flag still reveal nothing about~$b$.

To bound the probability~$p$ of failure, observe that the same pairs are unequal in~$X$ and in~$Z$.
For independent fair bits in~$X$ their number has distribution $\operatorname{Bin}(q, 1/2)$, so by Hoeffding's inequality the probability of fewer than $m = q/128$ unequal pairs is at most $e^{-q/8}$.
A uniform string is balanced with probability at least $1/(\ell + 1)$, so conditioning on balance gives $p \le (\ell + 1)e^{-q/8} < 10^{-3}$.

On success every original prefix bit has optimal error $(1-\delta)/2$, since the displayed prefix makes guessing any of these bits equivalent to guessing~$b$.
On failure it is $1/2$.
The omitted suffix accounts for $1/20$ of the bits, each with optimal error at most $1/2$.
For $\delta \ge 9/10$ the total error is at most $1/20 + p + 1/40<1/10$.
For $\delta \le 1/10$ it is at least $(19/20)(9/20)>2/5$.

Hardness also holds if the decoder must return a half-size subset, although our membership proof allows unrestricted guesses.
The decoder can guess~$b$, restore the prefix and fill a compatible suffix.
Such a suffix exists for either guess by balance and complementation.
Charging the whole suffix gives $(19/20)(1/20 + p/2) + 1/20<1/10$.

\subsection{Realization with no threshold labels or observation time}\label{sec:propagation}

We need to implement the observation from \cref{sec:slice} using only irreversible activations in an undirected graph.
First we eliminate negations using the fixed number of seeds.
We then arrange for signals to propagate in only one direction.
Finally, we ensure that by the penultimate round all vertices except the outputs are active, erasing the history of the computation.

\paragraph{Monotone computation.}

On inputs of weight $\ell/2$, the negation of $X_i$ says that at least $\ell/2$ of the other inputs are one.
Sorting with AND/OR comparators computes each such predicate.
Push negations to literals by dual evaluation.
This realizes the desired observation by a polynomial-size monotone circuit on the slice.
Use OR of all bits for true and AND of all bits for false.
Add a dummy false output and give every output a separate terminal copy vertex.

\paragraph{Forward propagation.}

Our rule requires two active neighbors, so one permanently active neighbor lets a vertex respond to a single signal.
For this purpose connect an anchor~$C$ to all candidates.
It activates at time one.
For each directed logical wire from~$u$ to~$v$ introduce distinct internal vertices $a, b', c$ and undirected edges from~$u$ to $a, b'$, from $a, b'$ to~$c$, and from~$c$ to~$v$.
Join $a, b'$ to~$C$, leaving~$c$ unanchored.
Also join OR and copy vertices to~$C$.
AND vertices have two incoming wires and no anchor.
No data wire uses~$C$ as its source.

After the anchor activates, an active~$u$ sends a signal through the relays in three steps to a copy or OR.
An AND needs both incoming signals.
Reverse transmission cannot start.
If~$u$ is off, the two first relays have only the anchor until~$c$ lights, and~$c$ has at most the receiving vertex until one of the relays lights.
Thus no outgoing wire can first activate its source.
This also protects unselected candidates.
With no additional paths all gates settle correctly by $1 + 3D$ for maximum logical depth~$D$ including terminal copies.

\paragraph{Erase all auxiliary states.}

Add an anchored OR~$w$ of all candidates via fresh wires of this same type.
Some seeds are active, so the first relays light at time two, their successors at three and~$w$ at four.
We want the last update to activate every output still off.
One round earlier we therefore need to activate all the relays feeding the outputs, without changing what the outputs read in that round.

Choose $T = 3D + 20$.
For each existing vertex other than $C, w$ and the terminal outputs, including candidates and wire interiors, add two private paths of length $T-4$ edges from~$w$ to it.
Make all path interiors disjoint and connect every interior vertex to~$C$.
Do not apply this operation recursively to path interiors.

Before time four none of these paths can reach~$w$ from its other endpoint.
An interior vertex needs an active path neighbor in addition to the anchor.
Hence, while a given endpoint remains dark, its paths can first light it only at time~$T$ by propagation from~$w$.
If it is already lit, propagation from it cannot affect other vertices before~$w$ is already lit.
All path interiors are active by $T-1$.
The two approaching signals force every remaining nonterminal vertex on at~$T$.
The terminal copies still read the correct computation at~$T$, since their incoming relays at $T-1$ are unaffected by this last update.
At $T + 1$ every terminal has its anchor and an active incoming relay.
The dummy terminal was off at~$T$, so the first fully active time is exactly $T + 1$.
The penultimate observation therefore has precisely the intended varying bits.
The graph is connected, simple and polynomial in size.

\section{Reflection of Exterior Angles}\label{sec:angles}

Choose a direction uniformly at random and record the height of the vertex farthest in that direction.
How symmetric is the distribution of heights about zero?

The directions in which a vertex maximizes the linear objective form its exterior normal cone.
The area cut out by this cone on the unit sphere is the vertex's exterior angle.
Taking the last coordinate as height, let $\omega(h)$ be the sum of the exterior angles at height~$h$, or zero if no vertex has that height.
Write~$S$ for the area of the whole sphere.

\begin{theorem}\label{thm:angles}
  Given a bounded full-dimensional rational polytope $P\subseteq[-1, 1]^d$ by linear inequalities, distinguishing
  \[
    \sum_{h>0}|\omega(h)-\omega(-h)| \le S/3
    \qquad\text{from}\qquad
    \sum_{h>0}|\omega(h)-\omega(-h)| \ge 2S/3
  \]
  is $\SZK$-complete.
  The sums range over the distinct nonzero absolute heights of vertices.
\end{theorem}

A uniformly random direction almost surely selects a unique maximizing vertex.
Its height has law $\mu_P(h) = \omega(h)/S$, so the normalized sum above is exactly $\Delta(\mu_P, -\mu_P)$.
This is the height projection of the zeroth curvature measure~\cite[Section~5]{Sch}.
Two vertices at the same height contribute to the same observation, so this test need not detect every failure of symmetry of the polytope.

\subsection{Membership in SZK}\label{sec:objectives}

We can sample a uniform direction by drawing a standard Gaussian vector and ignoring its length.
For a finite circuit we must round the objective coefficients, and we need to know how finely to round them to preserve the maximizing vertex with high probability.
We first show how to sample the rounded coefficients efficiently.
We allow arbitrary rational variances because the noise level in \cref{sec:gaussian} depends on a random sample.

\begin{lemma}\label{lem:normal}
  Given rational $a, v, w$ with $v, w > 0$ and an integer $p \ge 1$ in unary, we can sample in polynomial time from $N(a, v)$ rounded to the nearest multiple of~$w$, within statistical distance $2^{-p}$.
\end{lemma}

\begin{proof}
  Write the variate as $a + bG$ with $b > 0$ and $G$ standard normal.
  Conditioning on $|G| \le q = p + 3$ costs less than $2^{-p-1}$ in statistical distance.
  Squared rational comparisons locate the first and last rounding bins meeting $[a - qb, a + qb]$ by binary search.
  Their indices have polynomial bit length, even if the number~$H$ of bins is exponential.

  We locate the sampled bin by comparing one uniform draw in $[0, 1]$ with the conditional cumulative probabilities at bin boundaries.
  With $h = p + \ceil{\log(H + 1)} + 4$ bits of the draw and absolute error $2^{-h}$ in each probability, a comparison can change only within $2^{1-h}$ of a true boundary probability.
  A union bound over all boundaries costs less than $2^{-p-1}$, regardless of which comparisons the binary search makes.

  Only $O(\log(H + 1))$ probabilities are needed.
  In standard coordinates each is a ratio of integrals of $e^{-x^2/2}$ over a prefix of $[-q, q]$ and the whole interval.
  The denominator exceeds one and the integrand is bounded by one, so bisection to $h + O(1)$ fractional bits suffices for the standardized endpoint.
  Integrating the exponential series through $O(q^2 + h)$ terms gives the required accuracy by the factorial remainder bound, using rational arithmetic of polynomial bit length.
\end{proof}

With~$M$ input inequalities there are at most $2^M$ vertices, since active inequalities determine a vertex.
Let $\eta = 2^{-4M-20}$.
Applying \cref{lem:normal} independently with mesh $\eta/(2d)$ and error at most $\eta/d$ per coordinate couples the rational objective to a standard Gaussian vector within Euclidean error~$\eta$ except with probability at most~$\eta$.

A different maximizing vertex would require the true Gaussian to lie within~$\eta$ of a hyperplane perpendicular to some vertex difference.
Each such event has probability at most $\sqrt{2/\pi}\,\eta$ by one-dimensional normal density.
A union bound costs at most $2^{2M}\sqrt{2/\pi}\,\eta$.
We solve the rational linear program exactly, breaking ties lexicographically by successive optimizations.
Thus we can sample the maximizing vertex with statistical error below $2^{-2M-18}$, using reduced rational coordinates of polynomial bit length.
Comparing its height with the reflected height gives distances at most $0.36$ and at least $0.64$ in the two cases.
Since $0.36 < 0.64^2$, membership follows from \cref{sec:conventions} and complement closure.

\subsection{Hardness by making the non-input coordinates short}\label{sec:heights}

We want the sign of the height to identify a sampler and its magnitude to encode the sampler's output.
Then reflection compares the two output laws.
We first build a polytope in which each Boolean seed forces the correct height, then make a random objective select an almost uniform Boolean seed.

We start with polarized~$\SD$ samplers $C_0, C_1$, taking the close case as YES.
The selector~$b$ chooses the sampler and determines the sign of the height.
To reverse the sign of the entire encoding when $b = 1$, we complement each output bit before forming the height.
For seed coordinates $(b, x)$ in the unit cube, we use NOR gates to compute $y = C_b(x)$ and $u_j = y_j \oplus b$ for $1 \le j \le w$, where~$w$ is the common output length.
We implement constants by NORs of a seed bit so no coordinate needs to be fixed.
Introduce an unscaled coordinate~$v$ for each NOR gate on earlier values $p, q$.
Impose
\[
  0 \le v, \qquad v \ge 1-p-q, \qquad v \le 1-p, \qquad v \le 1-q \text.
\]
On Boolean inputs the output is forced.
For strictly fractional inputs the interval has nonempty interior inside $(0, 1)$, even with repeated operands.

We want to specify the height exactly at Boolean seeds without confining the whole polytope to a hyperplane.
We therefore allow slack that vanishes at $b = 0,1$ and is positive in between.
For the last coordinate~$t$ impose
\[
  B = \tfrac12-b + \sum_{j = 1}^w2^{-j-2}(2u_j-1)\text,
  \qquad |t-B| \le b, \qquad |t-B| \le 1-b\text.
\]
Here~$B$ abbreviates an affine expression, with no new equality constraint.
We also impose $|t| \le 1$.
There is a strictly feasible point by choosing seeds strictly inside, with $b = 1/2$, then gates strictly inside their intervals and $t = B$.
Thus the polytope is full dimensional.
On Boolean seeds, $t = B$ is positive for $b = 0$ and negative for $b = 1$, with
\[
  |t| = \tfrac12 + \sum_{j = 1}^w2^{-j-2}(2y_j-1)\text.
\]
This is an injective encoding of~$y$ independent of the selector.
With uniform Boolean seeds, reflecting the signed height swaps the two half-weight laws.
The positive and negative heights each contribute half of $\Delta(C_0, C_1)$ to the distance from reflection.

\paragraph{Why a random direction selects a Boolean seed.}

If we ignore the other coordinates, the signs of the Gaussian coefficients select a uniformly random seed.
To keep the other terms from changing that choice, it suffices to compare vertices.
Rationality gives a lower bound on how far any competing vertex must move in at least one seed coordinate.

\begin{lemma}\label{lem:short}
  Suppose a rational polytope in $[-1, 1]^d$ projects onto a cube $[0, 1]^m$ or $[-1, 1]^m$ in its first~$m$ coordinates, and each corner has a unique extension.
  In polynomial time we can find a positive rational scale~$\alpha$ for the remaining coordinates such that a standard Gaussian objective selects the extension of a uniform corner within statistical error $2^{-2d}$.
  Every smaller positive scale also works.
\end{lemma}

\begin{proof}
  Clear denominators in each inequality and let $H \ge 1$ bound the absolute integer coefficients.
  By Cramer's rule, every vertex coordinate has denominator at most $D = d! H^d$.
  Let $\epsilon = 2^{-4d-4}$.
  By the normal density bound and the second moment bound, the probability that any objective coefficient has magnitude outside $[\epsilon, 1/\epsilon]$ is at most $d(\epsilon + \epsilon^2) < 2^{-2d}$.

  Outside this exceptional event, any competing vertex loses at least $\epsilon/D$ on the seed terms, since its seed differs from the maximizing corner and every deviation costs objective value.
  It can gain at most $2d\alpha/\epsilon$ elsewhere.
  Hence $\alpha = \epsilon^2/(4dD)$ suffices and has polynomial bit length.
  Coupling to the corner determined by the Gaussian signs gives the claim.
\end{proof}

Since every Boolean seed has a unique extension, convexity gives the entire seed cube as the projection.
We therefore scale the gate coordinates and~$t$ by~$\alpha$ as in \cref{lem:short}, making the height $\alpha t$.
Scaling commutes with reflection, so the distance from reflection differs from $\Delta(C_0, C_1)$ by at most $2^{1 - 2d}$.
This preserves the promised thresholds for $d \ge 2$.

\paragraph{Rotation-invariant comparisons.}

We can dispense with the distinguished height axis by encoding the output in the squared norm of the maximizing vertex.
Given two polytopes, comparing the resulting laws under the~$\SD$ promise or their entropies under the~$\ED$ promise is $\SZK$-complete.
For membership we sample the vertices as in \cref{sec:objectives}.
With at most $2^M$ possible squared norms, the error bound there gives entropy error below $1/8$ by \cref{sec:fibers}, so two independent copies suffice for~$\ED$.

For hardness we compute $y = f(x)$ on $m \ge 1$ inputs without a selector.
We center the seed and gate coordinates at zero by replacing each value~$v$ with $2v - 1$.
For the last coordinate we use $B = 1/2 + \sum_j 2^{-j-2} y_j$ and impose $|t - B| \le \min(x_1, 1 - x_1)$ and $|t| \le 1$ in the original variables.
After scaling the~$k$ gates and~$t$ by \cref{lem:short}, every Boolean extension has squared norm
\[
  m + k\alpha^2 + \alpha^2 B^2\text.
\]
This reveals exactly~$y$.
We pad the two circuits to common input and output lengths and gate counts, and apply the lemma to both polytopes with a common scale.
Starting from polarized~$\SD$ or an entropy gap of two leaves room for the sampling error $2^{-2d}$, since the constructed polytopes have $O(d)$ inequalities.
Unused input bits ensure a sufficiently large minimum dimension.

\section{From Matching to Transport on Lattices}\label{sec:lattice}

For exterior angles we compared a distribution with its reflection by asking how much mass they have in common.
For a lattice we ask how far the mass must move.
We extend the matching problem of~\cite{latticeCS} in two directions.
In \cref{sec:independent} we keep the matching objective and allow new constraints on the closest points.
In \cref{sec:gaussian} every lattice point has positive mass and may divide it among several partners.
To use the same hardness argument for both problems we need a lower bound that holds even when we allow this splitting on the closest points alone.

\subsection{Three ways to pair points}\label{sec:costs}

Let~$\matB$ be a nonsingular integer column basis of a lattice $\lat \subseteq \Z^n$.
Write $d_i$ for the positive gcd of row~$i$, $\vecd = (d_i)_i$ and $\matD = \operatorname{diag}(\vecd)$.
Dividing each row by its gcd gives a basis $\matT = \matD^{-1} \matB$ of the normalized lattice $\matD^{-1}\lat$.
The projection of~$\lat$ on axis~$i$ is $d_i\Z$, so these side lengths are intrinsic in the given coordinates.
The \emph{box target} $\vect = \vecd/2$ is the center of the box with opposite corners $\veczero$ and~$\vecd$.
Its distance from the nearest multiple of $d_i$ in coordinate~$i$ is $d_i/2$, attained at zero and at $d_i$.
The origin attains all these minima simultaneously.
We call the set~$S$ of closest points the \emph{shell}.
In particular, the shell and its squared radius are
\[
  S = \set{\matD \vecu : \vecu \in \bit^n \cap \matT \Z^n}\text,
  \qquad r^2 = \norm{\vecd}^2/4\text.
\]
The cost of pairing $\matD \vecu$ and $\matD \vecv$ is the squared distance of their midpoint from~$\vect$, divided by $r^2$.
Only coordinates where the two bits agree contribute, so
\[
  c(\vecu, \vecv) = \sum_{i:u_i = v_i} w_i\text,
  \qquad w_i = d_i^2/\norm{\vecd}^2\text.
\]
We distinguish three ways to extend this cost to a collection of points.

\begin{itemize}
\item For even $\abs{S}$, the asymmetry~$A$ of~\cite{latticeCS} is the minimum average cost over partitions of~$S$ into unordered pairs.
\item Let $A_0$ be the minimum expected cost over \emph{couplings}, i.e., joint laws of two points each uniform on~$S$.
  Every partition induces a coupling, so $A_0 \le A$.
  Self-pairs and splitting mass are allowed here.
\item $A_G$ in \cref{sec:gaussian} uses a Gaussian distribution and its own second moment.
  It has no parity promise.
\end{itemize}

Both decision problems distinguish asymmetry at most $1/(4\gamma(n))$ from asymmetry at least $1/4$.
As in~\cite{latticeCS}, we fix a gap $\gamma(n)>1$ and require its stated bounds only for sufficiently large~$n$.
Throughout, $\epsilon>0$ and $0<\rho,\tau<1$ are fixed constants.

In particular, to prove hardness for both problems we aim for an explicit low-cost matching in the YES case and a lower bound on~$A_0$ in the NO case.

\subsection{The sampler and the circuit representation}\label{sec:triangular}

The \emph{triangular condition} of~\cite[Lemmas 2.2--2.3]{latticeCS} requires that in some coordinate order the normalized lattice has a lower-triangular basis with diagonal in $\{1, 2\}$.
Given any basis, we can test this condition and find such an order and basis in polynomial time~\cite[Lemma 2.2]{latticeCS}.
To see why the condition helps with sampling, write $\vecu = \matT \vecz$ for $\vecz \in \Z^n$ and impose $\vecu \in \bit^n$.

Once we have put the basis in triangular form, we can solve for the entries of~$\vecz$ in order.
In row $u_i = a_i + T_{ii}z_i$, the earlier entries of~$\vecz$ determine $a_i$.
A row with diagonal entry one is \emph{free}, since either bit determines an integral~$z_i$.
A row with diagonal entry two is \emph{forced}, since only the bit of the same parity as~$a_i$ works.
Thus with~$f$ free rows there are exactly $2^f$ shell points, and independent fair choices in these rows sample the shell uniformly.
The entries of~$\vecz$ have polynomial bit length by Cramer's rule.

Conversely, we can design the rows so that~$\vecz$ records a Boolean computation~\cite[Construction 3.2 and Lemma 3.3]{latticeCS}.
The input rows have $u_i = z_i$.
For earlier stored bits $p, q$, use
\[
  \begin{array}{c|c|c}
    \text{operation}&\text{new corner coordinate}&\text{stored coefficient}\\ \hline
    \text{copy}&u = 2z-p&z = p\\
    \text{OR}&u = 2z-p-q&z = p \lor q\\
    \text{AND-NOT}&u = 2z-p + q&z = p \setminus q
  \end{array}
\]
The requirement $u \in \bit$ proves each identity.
If a gate takes the same wire twice, a copy row supplies a distinct entry of~$\vecz$ so that the row gcd remains one.
Final copy rows put the output bits in~$\vecu$ as well.
By~\cite[Lemma 3.3 and Section~3.2]{latticeCS} this realizes any circuit mapping zero to zero with only linear overhead in its size, counting inputs and outputs.
For a function that does not preserve zero, we XOR its output with its value at zero.
When comparing two functions we apply a single translation to the joint function of the selector and seed, so that equality across the two sides is preserved.

Positive row scaling changes the weights and target while keeping~$\matT$ unchanged.
For a nonempty set~$J$ of display rows, scaling each by $\ceil{\sqrt n\,2^k}$ from the unit box leaves outside weight $\lambda \le 2^{-k}$.

In particular, on a supplied triangular basis we can take the bits of the free rows as inputs and observe a specified subset of the corner bits.
The reconstruction and counting results of \cref{sec:recovery,sec:range} apply with~$f$ input bits.
Indeed, forward substitution computes the observation, and the construction above realizes any circuit up to an injective relabeling of its outputs.

\subsection{Hardness for matchings and couplings}\label{sec:matching}

\paragraph{Hardness for SZK.}
A cheap pair should have complementary bits on the heavily weighted coordinates~$J$.
We therefore compare the distribution of these bits with its complement.
If the distributions are far apart, every coupling must fail to give complementary bits on a substantial fraction of the mass.
An error-correcting code ensures that each such failure costs a constant fraction of the weight on~$J$.

We use the close case of~$\SD$ as YES by complement closure~\cite{DBLP:journals/jacm/SahaiV03}.
We recall the construction of~\cite[Section~3 and Appendix B]{latticeCS}, with parameter $k \ge 8$.

\begin{enumerate}
\item \textbf{Polarize.} From an instance of size~$s_0$, construct samplers $C_0, C_1$ of total size $O(s_0 k\,\polylog(k))$ with common input and output lengths.
  Their statistical distance~$\delta_0$ is at most $2^{-k}$ in the close case and at least $7/8$ in the far case~\cite[Lemma B.1]{latticeCS}.
\item \textbf{Encode.} Use the linear-size binary encoder~$E$ of~\cite[Appendix B]{latticeCS} with pairwise relative distances in $[3/8, 1/2]$.
  Distinct codewords thus differ on at least $3/8$ of their bits, and a codeword and a complemented codeword differ on at least half.
\item \textbf{Implement.} Give each selector~$b$ and seed~$s$ one shell point whose bits on~$J$ are $F(b, s) = E(C_b(s)) \oplus b\vecone$, up to the common translation by $F(0,0)$ required in \cref{sec:triangular}.
  Scaling the rows in~$J$ as in \cref{sec:triangular} leaves weight $\lambda \le 2^{-k}$ elsewhere.
\end{enumerate}

Call the displayed bits the \emph{label} and let~$L$ be the law of the label of a uniform shell point.
We can ignore the common translation since it commutes with complementation.
Half the mass of~$L$ lies on codewords and half on their complements.
On the codewords, comparing~$L$ with its complement compares the encoded outputs of $C_0$ and $C_1$, each with weight $1/2$.
On the complements we get the same comparison in reverse.
Thus $\Delta(L, \overline L) = \delta_0$.

In any coupling of shell points, the first label must differ from the complement of the second with probability at least~$\delta_0$.
When this happens, the original labels agree on at least $3/8$ of their bits by the distance bounds above.
Conversely, we can pair across selectors by matching as many equal sampler outputs as possible and pairing the remaining seeds arbitrarily.
The fraction of unequal outputs is~$\delta_0$ by \cref{sec:fibers}, and every equal-output pair costs at most~$\lambda$.
Consequently
\begin{equation}\label{eq:coupling}
  (3/8)(1-\lambda)\delta_0\ \le \ A_0\ \le \ A\ \le \ \delta_0 + \lambda \text.
\end{equation}
The lower bound extends the matching bound of~\cite[Lemma 3.1]{latticeCS} to arbitrary couplings.
The dimension is $m = O(s_0k\,\polylog(k))$ because selection, translation, and the gate representation all have linear size overhead.

\paragraph{Hardness for NP.}
For unrestricted lattices we can concentrate almost all the weight on just one bit~$b$.
In the construction of~\cite[Section~4]{latticeCS}, this bit is free to vary on satisfying assignments but fixed on a single exceptional input needed to include the origin.

Given a SAT instance~$\phi$ of length~$s_0$, consider seeds $(b, x, y)$ where~$x$ is an assignment and~$y$ consists of $k \ge 8$ padding bits.
We accept every seed with $\phi(x) = 1$, and also the all-zero seed.
The padding makes the exception negligible whenever a satisfying assignment exists.
We give each accepted seed one further free bit so that the shell has even size.

The only information we need about the padding bits is whether they all vanish.
We can compute their OR in $\ceil{\log k}$ rows by repeatedly replacing their sum~$t$ by $\ceil{t/2}$ using $u = 2z - t$ and continuing with $t = z$.
The rejection bit~$p$ vanishes at zero, so we can compute it from $b,x$ and this OR by \cref{sec:triangular}.
A last row $u = 3z + 2p$ admits exactly one extension for $p = 0$ and none for $p = 1$.
Thus $m = k + O(s_0 + \log k)$~\cite[Eq. (4.1)]{latticeCS}.

Scale the row for~$b$ so that its weight is at least $1 - 2^{-k}$.
If~$\phi$ is satisfiable, we pair points for each satisfying assignment by flipping~$b$ and keeping all other input bits fixed.
At most one pair remains, from the exceptional seed, and it accounts for at most a $2^{-k}$ fraction of all pairs.
If~$\phi$ is unsatisfiable, every point has $b = 0$.
Hence $A \le 2^{1-k}$ or $A_0 \ge 1-2^{-k}$.

\paragraph{Parameter rule.}

Both constructions give $A_0 \le A \le 2^{1-k}$ in YES and $A_0>0.32$ in NO.
It suffices to ensure $2^k \ge 16\gamma(n)$, leaving room for the approximation in the Gaussian problem.
We choose~$k$ from the source size alone, without evaluating~$\gamma$.
For $n = m$ or $m + O(\log^2 m)$ and $\gamma \le 2^{n^\rho}$ choose $k = s_0^a$ with integer $a>\rho/(1-\rho)$.
Then $n^\rho = o(k)$.
For SAT and $\gamma \le 2^{n-n^\tau}$ choose integer $a>1/\tau$, giving $n-k = o(n^\tau)$.
Pad sources to a fixed minimum size.
These choices have polynomial cost.

\subsection{Membership in SZK from approximate shell sampling}\label{sec:projection}

For the independent-set application we need to know how accurately we must sample the shell.
We recall the random projection of~\cite[Appendix A]{latticeCS}.
For a shell of even cardinality, draw $\matD \vecu$ uniformly from~$S$.
Independently draw scores $\tau_i$ uniform in $[0, d_i^2]$, choose~$j$ independently with probability $w_j$, and let $J = \{i:\tau_i \ge \tau_j\}$.
Output $(J, \vecu_J)$ on one side, $(J, \overline{\vecu_J})$ on the other.
By~\cite[Lemma A.1]{latticeCS}, the statistical distance $\delta_*$ between the message distributions satisfies
\begin{equation}\label{eq:projection}
  A \le \delta_* \le (n + 1)A/2 \text.
\end{equation}
The point of the random order is that the visible sets are nested once the scores are fixed.
This lets one pairing minimize the fraction of noncomplementary pairs simultaneously for every possible cutoff.
For the other direction, a coordinate~$i$ is visible with probability at most $(n + 1)w_i/2$, so the expected fraction of noncomplementary pairs in a minimum-cost matching is at most $(n + 1)A/2$.

To implement this experiment we draw the integer parts of the scores uniformly from $\{0, \ldots, d_i^2 - 1\}$ and break ties by a uniform permutation, which has the same effect as comparing independent uniform fractional parts.
Capping rejection sampling at~$n$ trials per integer draw introduces negligible error.
Replacing the uniform shell point by a sample within statistical distance $\eta/2$ changes each message law by at most $\eta/2$ and hence their distance by at most~$\eta$.

For $\gamma \ge (1/2 + \epsilon)n$, the YES case of \eqref{eq:projection} gives a limiting upper bound of $1/(4 + 8\epsilon)$, whereas the lower bound in the NO case is $1/4$.
If $\eta = o(1)$, we can choose two fixed thresholds strictly between these constants.
Membership follows from~$\SD$ for separated constants~\cite{huLiu,allSD} and closure under complement.
The polarization theorem of~\cite{DBLP:journals/jacm/SahaiV03} suffices for $(2 + \epsilon)n$ since the YES bound is then strictly below $(1/4)^2$.
Enumerate corners and pairings for finitely many small dimensions.

\section{Independent-Set Constraints on Closest Points}\label{sec:independent}

By \eqref{eq:projection}, membership in~$\SZK$ only requires approximately uniform shell samples.
We can therefore allow constraints that make counting shell points hard, provided we can still sample efficiently.
We illustrate this distinction by allowing pairs of input bits that cannot both be one.

We retain the box target, the even-shell promise and the matching cost~$A$ of~\cite{latticeCS}.
To specify the forbidden pairs, we use a graph with one vertex per input bit and one edge per pair.
Let~$M$ be its edge-by-vertex incidence matrix, with exactly two ones in each row.
We require the \emph{supplied} normalized basis to have the form
\[
  \matT =
  \begin{pmatrix}
    I&0&0\\
    M&3I&0\\
    *&*&R
  \end{pmatrix}\text.
\]
The first block supplies the input bits, the second enforces the edge constraints and the last allows the same computations as in \cref{sec:triangular}.
Here~$R$ is lower triangular with diagonal entries in $\{1, 2\}$, the stars denote arbitrary integer blocks, and every full row of~$\matT$ has gcd one.

We bound the degree of the graph, i.e., the maximum column weight of~$M$ alone.
Repeated edges count toward this bound even though they impose the same constraint.
We allow empty blocks and require only that some choice of block boundaries satisfy the bound.
We can find such boundaries by trying all possibilities.

\begin{theorem}\label{thm:independent}
  The following bounds hold as a function of the maximum column weight of~$M$.

  \begin{itemize}
  \item For weight at most five, the problem is $\SZK$-complete for $(1/2 + \epsilon)n \le \gamma(n) \le 2^{n^\rho}$.
  \item Even for weight at most three, computing the exact shell size is \#P-hard under polynomial-time oracle reductions.
  \item For weight at most six, the problem is $\NP$-hard for $1<\gamma(n) \le 2^{cn}$ for some absolute $c>0$.
  \end{itemize}
\end{theorem}

The difference between five and six comes from the distribution on independent sets.
At degree five we can approximate that distribution efficiently.
At degree six we can make almost every independent set encode a large cut whenever a solution exists.

\subsection{Sampling and counting}\label{sec:sampling}

The first rows give bits $x_i$.
Each edge row has $x_i + x_j + 3z \in \bit$.
A sum zero or one forces $z = 0$ and a sum two is impossible.
Consequently each independent set has exactly $2^f$ extensions, with~$f$ the number of free rows in~$R$, by \cref{sec:triangular}.
Independent fair free bits turn an approximately uniform independent set into an equally accurate shell sample.

At maximum degree five the hard-core model at activity one is below the tree threshold $4^4/3^5 = 256/243$.
Weitz's sampler~\cite[Cor. 2.8]{Wei06} therefore generates each independent set within a factor $1 \pm n^{-2}$ of its uniform probability.
This gives statistical error at most $1/(2n^2)$, which suffices by \cref{sec:projection}.
Hardness follows from \cref{sec:matching} by taking the first two blocks empty.

\paragraph{Exact counting.}

Even on cubic graphs, counting independent sets exactly is \#P-complete~\cite[Thm. 3.1]{Gre00}.
Appending one free bit to the incidence construction makes the shell size even and exactly twice the count.
We can also guarantee the NO case without changing that size.
Indeed, the entry~$z_e$ of~$\vecz$ for any edge~$e$ is always zero, so the forced row $u = 2z + z_e$ gives a constant zero bit and has gcd one.
Scaling this row by the final dimension~$n$ gives it weight at least $1/4$, which every pair pays.
Dividing the shell size by two therefore recovers the count even on promised instances.

\subsection{A single reduction for both NP-hardness proofs}\label{sec:predicate}

To make the asymmetry small, we want most shell points to have a partner that differs in one heavily weighted coordinate.
Suppose we have a graph and a circuit for a predicate~$P$ on its independent sets.
In the YES case a uniform independent set passes with probability at least $1 - 2^{-q}$, whereas in the NO case none passes.

We append one free bit~$b$ and use \cref{sec:triangular} to display $b \land P(x)$, where~$x$ encodes the independent set.
This function maps zero to zero regardless of~$P$, so all rows after~$b$ can be forced.
Scaling the display row by $\ceil{\sqrt n\,2^q}$ leaves total weight at most $2^{-q}$ on the other coordinates.

Each independent set has exactly two extensions, one for each value of~$b$.
Pairing them costs at most $2^{-q}$ whenever the set passes, so in the YES case $A \le 2^{1-q}$.
In the NO case the display is constant, so every pair costs at least $1 - 2^{-q}$.
Thus $q \ge \log\gamma(n) + 3$ suffices.
The two reductions below differ in how they make passing sets predominate in the YES case.

\subsection{Bounded degree six via phase weights}\label{sec:phases}

We apply \cref{sec:predicate} with a test for a large cut.
Our starting point is the hardness of approximating MaxCut on graphs of maximum degree three~\cite{AK00}.
For some fixed rational $a > b > 0$, it is $\NP$-hard to distinguish a graph with a cut of size at least $aE$ from one in which every cut has size at most $bE$, where~$E$ is the number of edges~\cite[Thm.~5.1]{CK}.
After discarding isolated vertices, the number~$m$ of vertices satisfies $E \ge m/2$.

Our task is to build a graph of maximum degree six in which a uniform independent set tells us how to cut the original graph.
In the YES case the cut must have size at least $(a + b)E/2$ except with probability at most $2^{-m}$.
In the NO case no cut can pass this test.

We use a construction of Sly and Sun~\cite[Section~4]{SS12} that gives a multiplicative advantage to each edge crossing the cut.
It applies at degree six because the activity of the uniform independent-set distribution is one, above the tree threshold $5^5/4^6$.
By making the advantage per edge large enough, we can make even a single optimal cut outweigh all the failing cuts combined.

\paragraph{Encoding a cut.}

For each vertex~$v$ of the original graph take a copy of the same bipartite graph of maximum degree six, with sides called positive and negative.
An independent set assigns~$v$ to whichever side has more occupied vertices in its copy, breaking ties by a fixed rule.
We call this choice the \emph{phase}~$y_v$.
Thus the phases~$y$ specify a cut, whose size we denote by $\mathrm{cut}(y)$.

To connect the copies we reserve $3L$ vertices on each side, called \emph{ports}, each with room for one more incident edge.
Here~$L$ is an even constant to be chosen below.
For each original edge we join the corresponding copies by~$L$ edges between their positive sides and~$L$ between their negative sides.
Each original vertex has at most three neighbors, so we can give each new edge its own ports.

\paragraph{Why crossing edges are favored.}
Choosing a uniform independent set of the assembled graph amounts to choosing independent sets uniformly and independently in the separate copies, then conditioning on respecting the new edges.
We first analyze an idealized distribution for one isolated copy.
Its phase is fair, and conditional on the phase, its ports are occupied independently.
On the side chosen by the phase the occupancy probability is~$p$, and on the other it is~$p'$, for distinct constants $p,p' \in (0,1)$ independent of~$L$.

Fix the phases and consider one original edge.
For each of its~$L$ pairs of new edges, one positive and one negative, the probability that neither edge has both endpoints occupied is
\[
  \Gamma = (1 - p^2)(1 - (p')^2) \quad\text{for equal phases}, \qquad
  \Theta = (1 - pp')^2 \quad\text{for opposite phases}\text.
\]
Since $\Theta - \Gamma = (p - p')^2 > 0$, crossing the cut gives an advantage of $R^L$, where $R = \Theta/\Gamma > 1$.
Distinct edges use distinct ports, so these factors multiply.
The probability of choosing phases~$y$ and respecting all the new edges in the ideal model is therefore
\[
  2^{-m} \Gamma^{LE} R^{L\,\mathrm{cut}(y)}\text.
\]

\paragraph{From the ideal model to independent sets.}
For any fixed~$L$ we can choose the bipartite graph so that the probability of each joint assignment of the phase and all port bits is within a factor of two of its ideal probability.
Indeed, by symmetry and the vanishing probability of a tie~\cite[Lemma~3.1]{SS12}, the phase approaches a fair bit.
Conditional on either phase, the port distribution approaches the corresponding product law~\cite[Proposition~4.2]{SS12}.
Since there are only constantly many assignments and all their ideal probabilities are positive, sufficiently small statistical distance gives the stated factor.
We can fix one such graph for every input size.

Over the~$m$ copies the error factor is at most $2^m$ in either direction.
The same bound holds after summing over the port assignments that respect the new edges.
Thus when we compare two phase strings the common factor $2^{-m}\Gamma^{LE}$ cancels, and the ratio incurs a factor of at most $4^m$.

In the YES case let~$y^*$ give an optimal cut.
Every failing~$y$ cuts at least $(a - b)E/2$ fewer edges than~$y^*$.
Under the uniform law on independent sets of the assembled graph, the probability of any such~$y$ relative to that of~$y^*$ is therefore at most $4^m R^{-L(a-b)E/2}$.
Summing over at most $2^m$ phase strings gives
\begin{equation}\label{eq:phases}
  \Pr[\text{failure}] \le 8^m R^{-L(a-b)E/2}
  \le \parens[\big]{8 R^{-L(a-b)/4}}^m\text.
\end{equation}
Choosing~$L$ large enough makes the parenthesized quantity at most $1/2$, as required in \cref{sec:predicate} with $q = m$.

\paragraph{Dimension and gap.}
To obtain a gap exponential in the lattice dimension, we need the dimension to grow only linearly with~$m$.
The assembled graph has $O(m)$ vertices and edges because the bipartite graph is fixed.
To test the cut, we determine each phase by a constant-size circuit, compute one XOR per original edge and sum the resulting bits in a balanced tree.
Level~$j$ of the tree uses $O(m/2^j)$ additions of $O(j)$-bit numbers, so the whole test has linear size, including the final comparison.
By \cref{sec:triangular} the resulting dimension satisfies $n \le C_0m$ for an absolute constant~$C_0$.
Taking $c = 1/(2C_0)$ gives $\log\gamma(n) \le cn \le m/2$, so $q = m$ suffices for all sufficiently large~$m$.
Disjoint copies of the source graph preserve the fraction of edges in a maximum cut and let us meet this minimum size.

\subsection{Elementary alternative without the degree bound}\label{sec:unbounded}

Without a degree bound there is a direct proof of $\NP$-hardness up to $\gamma(n) = 2^{n^\rho}$.
For Independent Set on~$m$ vertices with threshold~$t$, replace each vertex by $r = m + 1$ independent copies and each edge by the complete bipartite graph on its two groups.
The groups containing at least one selected copy form an independent set in the original graph, which we call the support.
A support of size~$s$ has exactly $W^s$ representatives, where $W = 2^r - 1$ counts the nonempty subsets of a group.
If a support of size at least~$t$ exists, it has at least $W^t$ representatives whereas all smaller supports together have at most $2^m W^{t-1}<W^t$.
Thus the threshold holds with probability above half in YES and zero in NO.

Use~$q$ disjoint copies and test whether any support passes.
OR within groups and use an AND/OR sorting network on the resulting bits.
This meets the hypothesis of \cref{sec:predicate} with $n = O(qm^4)$, dominated by the edges.
Take $q = m^d$ for integer $d>4\rho/(1-\rho)$, so $n^\rho = o(q)$.
Isolated vertices with a corresponding threshold increase handle small instances.

\section{Gaussian Lattice Centrosymmetry}\label{sec:gaussian}

What if we give every lattice point a chance to participate in the matching, with points nearer the target receiving more weight?
With unequal weights, even a single point may need several partners.
We therefore ask how much it costs to transport the distribution to its reflection about the target.

The projection argument of \cref{sec:projection} relies on all closest points being corners of one box.
Instead we reveal a noisy version of the entire point.
Nearby points are hard to distinguish through the noise, so a cheap transport plan makes the two message distributions close.
For the converse we show how to construct a cheap transport plan whenever the messages can often be made to agree.

\subsection{Definition and theorem}\label{sec:transport}

For a rational target~$\vect$ and a positive rational width~$\sigma$, give each $\vecx \in \lat$ mass proportional to $\exp(-\norm{\vecx - \vect}^2/(2\sigma^2))$.
Let~$P$ be the centered law of $X = \vecx -\vect$, $Q = -P$, and $R^2 = \E\norm{X}^2$.
Define
\[
  A_G = \min_{X, X' \sim P}\frac{\E\norm{(X + X')/2}^2}{R^2}
  = \frac{W_2^2(P, Q)}{4R^2}\text.
\]
The minimum is over joint laws with the specified marginals.
Reflecting the second partner gives the equality, where $W_2$ is quadratic Wasserstein distance.
Tightness of couplings and lower semicontinuity give attainment.
There is no evenness condition.
Convexity gives $0 \le A_G \le 1$.
The cost is zero exactly when reflection preserves the distribution.
Since the weights depend only on distance from the target, this is equivalent to reflection preserving the lattice, i.e., $2\vect \in \lat$.
Scaling lattice, target and width together leaves $A_G$ unchanged.

\begin{theorem}\label{thm:gaussian}
  For Gaussian Lattice Centrosymmetry at the box target, with the thresholds of \cref{sec:costs}, we have the following guarantees.

  \begin{itemize}
  \item Under the intrinsic triangular condition of \cref{sec:triangular}, Gaussian Lattice Centrosymmetry is $\SZK$-complete for $52n \le \gamma(n) \le 2^{n^\rho}$.
    More generally the lower endpoint can be $Cn$ for every fixed $C>162/\pi$.
  \item For unrestricted lattices it is $\NP$-hard for $1<\gamma(n) \le 2^{n-n^\tau}$.
  \end{itemize}

  Both hardness results already hold at $\sigma = 1$, even when the total mass of the closest shell is negligible in~$n$.
  Membership allows arbitrary binary-encoded rational widths.
  Using only the polarization theorem of~\cite{DBLP:journals/jacm/SahaiV03} for~$\SD$ gives $1600n$ in place of $52n$.
\end{theorem}

\subsection{A product law for distances}\label{sec:distances}

We need both an efficient sampler and a good estimate of the scale at which to add noise.
The triangular condition gives both, because the absolute coordinate differences are independent even when their signs are dependent.

Recall that in the shell sampler of \cref{sec:triangular} we write a point as $\matD \vecu$ and choose between $u_i = 0$ and $u_i = 1$ in each row.
The only property of these two choices that matters for solving the triangular system is that they have opposite parity.
The same holds at every possible distance from the target in coordinate~$i$.

Indeed, at distance $d_i(k + 1/2)$ the two choices are $u_i = -k$ and $u_i = k + 1$.
Let $K_i$ denote this nonnegative integer~$k$.
For \emph{every} vector of indices $(K_1, \ldots, K_n)$, each free row still gives two choices and each forced row gives one.
Thus exactly $2^f$ lattice points realize the vector, where~$f$ is the number of free rows.

These points all have the same Gaussian weight.
Since their number is independent of the indices and the weight factors over coordinates, the indices are independent, with
\[
  \Pr[K_i = k]\ \propto \ \exp\big(-d_i^2k(k + 1)/(2\sigma^2)\big)\text.
\]
To sample a point, we first draw the indices and then solve the triangular system in order, choosing independently and uniformly between the two possibilities in each free row.

\paragraph{Uniform radius estimate.}

The minimum squared distance in coordinate~$i$ is $d_i^2/4$.
Let $U_i = d_i^2 K_i(K_i + 1)$ be the excess over this minimum.
We can bound the tail of~$U_i$ without estimating the normalizing constant.
Indeed, the weight at $j + k$ is at most the weight at~$j$ times $\exp(-d_i^2 k(k + 1)/(2\sigma^2))$.
Summing over $j \ge 0$ and dividing by the total weight gives
\[
  \Pr[K_i \ge k] \le \exp\parens[\big]{-d_i^2 k(k + 1)/(2\sigma^2)}\text.
\]
Rounding~$u$ up to the next attainable excess gives $\Pr[U_i \ge u] \le e^{-u/(2\sigma^2)}$.
Integrating this tail bound yields $\E U_i \le 2\sigma^2$ and $\E U_i^2 \le 8\sigma^4$.

To show that the radius concentrates relative to its typical size, we also need a lower bound on~$R^2$.
Each coordinate contributes at least a constant times $\sigma^2$.
For $d_i \ge \sigma/2$ this follows from the minimum squared distance $d_i^2/4$ alone.
For smaller~$d_i$, let $a = \sigma/d_i > 2$.
At least $a/2$ integers in $[a, 2a]$ have weight at least $e^{-3}$ each, and the normalizer is at most $1 + a\sqrt{\pi/2} \le 2a$ by integral comparison.
On this interval the distance is at least~$\sigma$.
Summing and using independence, for either centered law we obtain
\begin{equation}\label{eq:concentration}
  \begin{aligned}
    R^2& = \sum_i(d_i^2/4 + \E U_i) = \Theta(\norm{\vecd}^2 + n\sigma^2), \\
    \Var(\norm{X}^2)& \le 8n\sigma^4, \qquad
    \E\left|\norm{X}^2/R^2-1\right| = O(n^{-1/2})\text.
  \end{aligned}
\end{equation}

\subsection{Comparing noisy observations}\label{sec:noise}

If we revealed an exact sample, even a tiny displacement between the two supports could make them disjoint.
Adding noise hides small displacements.
How much noise should we add?
We want its typical length to be a fixed fraction~$s$ of the root mean square distance~$R$ from the target.
By \eqref{eq:concentration}, the length of an independent sample~$V$ is a good estimate of~$R$, so we can set the scale without computing the second moment.

\begin{lemma}\label{lem:noise}
  Consider two experiments drawing~$X$ from~$P$ and~$Q$, respectively.
  In either experiment draw $V \sim P$ and $G \sim N(0, I_n)$ independently of each other and of~$X$.
  Use noise $Z = s\norm{V}G/\sqrt n$ for a fixed $s>0$.
  Output only $\widehat M$, obtained by rounding $M = X + Z$ to the nearest multiple of $1/n$ in each coordinate.

  The two message laws have statistical distance~$\delta$ satisfying
  \begin{equation}\label{eq:noise}
    (1 + s^2)A_G-s^2-O(n^{-1/2})\ \le \ \delta\
    \le \ \sqrt{2/\pi}\,\frac{\sqrt{n A_G}}{s}(1 + o(1)) + o(1)\text.
  \end{equation}
\end{lemma}

Only equal second moments, the last estimate in \eqref{eq:concentration} and $R \ge \sqrt n/2$ for rounding are needed.
In particular the estimate does not require the coordinate signs to be independent.

\begin{proof}
  \textbf{Upper bound.} We use the coupling argument for smoothing by additive noise, as in the one-dimensional bound of Polyanskiy and Wu~\cite[Prop. 7]{PW14}.
  Couple $X \sim P$ and $Y \sim Q$ optimally and use a common independent~$V$ in the conditional comparison.
  Gaussian translates separated by~$h$ with coordinate standard deviation~$b$ have distance $2\Phi(h/(2b))-1 \le h/(b\sqrt{2\pi})$ by integration on the bisecting half-space, where $\Phi$ is the standard normal CDF.
  Rounding contracts distance.
  By \eqref{eq:concentration} we have $\norm{V} \ge (1-n^{-1/4})R$ except with probability $o(1)$.
  Charge the exceptional probability in full.
  Otherwise use $b = s\norm{V}/\sqrt n$, convexity under mixtures and $\E\norm{X-Y} \le 2R\sqrt{A_G}$.

  \textbf{Lower bound.}
  We construct a coupling of signals $X \sim P$ and $Y \sim Q$ by first coupling their rounded messages to agree with probability $1 - \delta$.
  Given the messages, draw the signal and noise on each side from their conditional law given that side's message.
  This preserves the joint law of signal and noise on each side.
  We need only the existence of this coupling.

  On agreement we can estimate both signals by the same vector.
  A good estimate of both puts the signals close to each other, which is exactly what we need for a cheap coupling.
  To choose the estimate, first ignore rounding and consider a multiple~$cM$ of the noisy message.
  Its mean squared error divided by $R^2$ is $(1 - c)^2 + c^2s^2$ by independence and the zero mean of the noise.

  This expression is minimized at $c = 1/(1 + s^2)$, with value $D_s = s^2/(1 + s^2)$.
  Since agreement can depend on the estimation error, we need the error itself to be close to this value.
  On each side we have
  \begin{equation}\label{eq:estimate}
    \E\left|\frac{\norm{X-c\widehat M}^2}{R^2}-D_s\right| = O(n^{-1/2})\text.
  \end{equation}
  Indeed $X-cM = (1-c)X-cZ$.
  The variable $\norm{Z}^2/R^2 = s^2(\norm{V}^2/R^2)(\norm{G}^2/n)$ is within $O(n^{-1/2})$ of $s^2$ in mean absolute deviation by independence, \eqref{eq:concentration} and $\Var(\norm{G}^2/n) = 2/n$.
  Also $\E\langle X, Z\rangle^2 = s^2R^4/n$.
  The constants sum to $(1-c)^2 + c^2s^2 = D_s$.
  Rounding moves the message by at most $1/(2\sqrt n) \le R/n$, contributing $O(1/n)$ after normalization by Cauchy–Schwarz.

  Take $w = c\widehat M$ on agreement and zero otherwise.
  Always
  \[
    \norm{X-Y}^2/4 \le (\norm{X-w}^2 + \norm{Y-w}^2)/2\text.
  \]
  Apply \eqref{eq:estimate} to the contribution from agreement and \eqref{eq:concentration} to the rest.
  Both estimates bound unconditional mean absolute deviations, so inserting the event indicators can only decrease the error bounds.
  In particular, we need no independence between agreement and the signals.
  This gives $A_G \le (1-\delta)D_s + \delta + O(n^{-1/2})$, which rearranges to \eqref{eq:noise}.
\end{proof}

\subsection{Reduction to SD}\label{sec:thresholds}

For $\gamma \ge Cn$, substituting the promise thresholds into \eqref{eq:noise} bounds the limiting message distance from above in the YES case and from below in the NO case.
To separate the two cases we need
\[
  \frac{1}{s\sqrt{2\pi C}} < \frac{1 - 3s^2}{4}\text.
\]
The best choice maximizes $s(1 - 3s^2)$, giving $s = 1/3$ and allowing every $C > 162/\pi$.
For example, at $C = 52$ the left side is below $0.165971$ and the right side is $1/6$.
Thus even after the vanishing sampling errors analyzed below, we can use the fixed thresholds $0.1661$ and $0.1665$ for all sufficiently large~$n$.
Membership follows from~$\SD$ for arbitrary separated constants~\cite{huLiu,allSD} and closure under complement.

For the original polarization theorem of~\cite{DBLP:journals/jacm/SahaiV03}, we need the upper bound in the YES case to be smaller than the square of the lower bound in the NO case.
Taking $s = 1/4$ and $C = 1600$ gives bounds below $0.039895$ and equal to $13/64$, respectively, so we can use $0.04 < 0.201^2$.

\subsection{From ideal draws to finite circuits}\label{sec:precision}

The numerical values of the width and side lengths can be exponential in the input length~$L$.
Use $p \ge L + 10$ with $L \ge n$, increasing by a fixed constant as needed.
The following routines use time and coins polynomial in $p, L$.

\paragraph{Indices.}

For $a = \sigma/d_i$ and $m_i = \max(1, \ceil{a})$ propose~$k$ uniformly from $0 \le k<pm_i$ and accept with probability $\exp(-k(k + 1)/(2a^2))$.
The omitted mass is at most $e^{-p^2/2}$.
The retained weight is $\Omega(m_i)$ by the zero term for $a \le 2$ and the first $\floor{a}$ terms otherwise.
Each proposal therefore succeeds with probability $\Omega(1/p)$.
Truncate uniform-integer rejection at $p^2$ trials and the outer sampler at $p^3$ with fixed fallback.
Approximate acceptance within $2^{-p}$ by using zero for exponent magnitude above~$p$, and otherwise a Taylor polynomial with sufficiently large constant times~$p$ terms by the factorial remainder bound.
Exact rational evaluation followed by dyadic rounding is polynomial.
Coupling to ideal draws costs at most $\poly(p)2^{-p}$ plus exponentially small tail and timeout errors.
The resulting integers and the triangular solve have polynomial bit length.

\paragraph{Rounded normals.}

Conditional on $X, V$, the message coordinates in \cref{lem:noise} are independent rounded normals with means~$X_i$, rational variance $s^2\norm{V}^2/n$ and mesh $1/n$.
By \cref{lem:normal} their joint sampling error is at most $n2^{-p}$.
Together with the index sampler, this gives polynomial-time constructible circuits with vanishing error on each side of the~$\SD$ comparison.

\paragraph{Finitely many exceptional dimensions.}

Even in a fixed dimension the width can be so large that enumerating likely lattice points is impractical.
Instead we approximate the transport problem on a fixed finite grid.
First divide all distances by $H_0 = \max(\sigma, d_1, \ldots, d_n)$.
By \cref{sec:distances} the second moment stays bounded above and away from zero, and the fourth moment stays bounded, for each fixed dimension.
Clip to a large constant cube and round to a fine constant mesh.
The tail second moment outside radius~$B$ is at most the fourth moment divided by $B^2$, so the induced $W_2$ error can be made arbitrarily small.
Estimate the finite probabilities to fixed total variation accuracy with probability at least $2/3$ by sampling and Hoeffding.
On this grid squared transport error is bounded by squared diameter times total variation.
A perturbation of size~$h$ in $W_2$ changes distance to reflection by at most $2h$ and root second moment by at most~$h$.
Solve the resulting finite transportation linear program to approximate $A_G$ within any fixed tolerance.
Each exceptional dimension has a positive fixed promise gap.
This gives a $\BPP$ algorithm in these dimensions, hence membership in~$\SZK$.

\subsection{One hardness transfer at fixed width}\label{sec:scaling}

To transfer hardness from the shell to a Gaussian of width one, we enlarge the lattice until the Gaussian puts almost all its mass on the closest points.
Because transport cost is quadratic, we must also bound the contribution of the remaining points to the second moment.

Take either construction of \cref{sec:matching} in dimension~$m$.
Set $\sigma = 1$ and multiply every original row and target coordinate by $F = 2^m$.
This preserves the normalized shell costs.
Let $\nu$ be uniform on the scaled centered shell and~$r$ its radius.
We claim
\begin{equation}\label{eq:transfer}
  |A_G-A_0| \le \exp(-\Omega(F^2))\text.
\end{equation}
We no longer assume triangularity, so the distance indices from \cref{sec:distances} need not be independent.
We only use the fact that each index vector admits at most $2^m$ choices of signs.
Since every scaled side length~$d_i$ is at least~$F$, a point with indices $k_i$ has excess squared distance
\[
  U = \sum_i d_i^2 k_i(k_i + 1) \ge 2 F^2 \sum_i k_i\text.
\]
Dividing all weights by the weight of the origin gives each point weight $e^{-U/2}$ and leaves the normalizing sum at least one.
Using $(1 + U)e^{-U/2} \le 4e^{-U/4}$ and summing the geometric series over all nonzero index vectors gives
\[
  \E[(1 + U)\mathbf1_{\rm off\ shell}]
  \le 4 \cdot 2^m\big((1-e^{-F^2/2})^{-m}-1\big)
  \le e^{-\Omega(F^2)}\text.
\]
To couple the Gaussian with the uniform shell distribution~$\nu$, keep every draw on the shell and replace every other draw by an independent uniform shell point.
This works because the Gaussian conditioned on the shell is already uniform.
The squared distance moved in a replacement is at most $2(r^2 + U) + 2r^2$.
Hence $W_2(P, \nu)/r \le e^{-\Omega(F^2)}$ and $R^2 = r^2 + \E U$.
By the triangle inequality the distances of $P$ and~$\nu$ to their respective reflections differ by at most $2W_2(P, \nu)$.
Normalizing by the corresponding second moments gives \eqref{eq:transfer}.

Now use \eqref{eq:coupling} or the SAT bounds and the parameter rule of \cref{sec:matching}.
The error in \eqref{eq:transfer} fits the YES margin $1/(8\gamma(n))$ and the constant NO margin.
The scale has only $m + 1$ bits.
Crucially, the NO case of each construction already gives a lower bound on~$A_0$, the cost when mass may split.
A lower bound on the matching cost~$A$ alone would leave open the possibility of a cheap Gaussian coupling.

\subsection{Negligible mass on the closest shell}\label{sec:padding}

The scaling argument concentrates almost all the mass on the shell.
To show that this concentration is unnecessary, we add a few short coordinates.
Each one reduces the shell probability by a constant factor while adding only a bounded amount to the second moment.

Append $\ell = \ceil{\log(m + 1)}^2$ rows $x_{m + j} = z_1 + 2z_{m + j}$ to the scaled basis, where $z_1$ is the first original coefficient.
Each new gcd is one and target coordinate $1/2$.
The triangular restriction survives in the~$\SD$ construction.
Conditioned on the original point the new coordinates independently range over one parity class each.
Reflection about $1/2$ exchanges the two classes, so the normalizer is independent of the old point and its marginal is unchanged.

The conditional probability that an added coordinate is as close as possible to $1/2$ is
\[
  p_0 = \parens[\bigg]{\sum_{k \ge 0} e^{-k(k + 1)/2}}^{-1} \le (1 + e^{-1})^{-1} < 1\text.
\]
Thus the closest shell has probability at most $p_0^\ell = \exp(-\Omega(\log^2 n))$.
The extra second moment $J \le (1/4 + 2)\ell$ by the one-coordinate tail estimate.
With $R_0^2$ the old second moment, projection of a coupling and conditional extension of an old optimum give
\[
  R_0^2 A_{\rm old} \le (R_0^2 + J)A_{\rm new} \le R_0^2 A_{\rm old} + J \text.
\]
The last term uses convexity of squared norm.
Since $R_0^2 \ge m4^m/4$, the change is $O(\ell/(m4^m)) = o(1/\gamma(n))$.
The dimension rule already permits this padding.
The high-weight coordinates still concentrate near their original shell.
Whether several distance levels can contribute substantially to the transport cost on hard inputs is a stronger question.

\section{Open Questions}

Can we replace the parallel queries for a single range threshold by one many-one reduction?
In the graph realization, degree five suffices to suppress backward signals while computing a nonlinear gate.
Does degree four suffice?

For independent-set constraints, both hardness proofs exploit a suffix of the basis that can perform a general computation.
What is the complexity when the basis consists of just the input and incidence blocks?
For an even shell, can splitting mass among partners ever lower the minimum matching cost?
Finally, the Gaussian construction puts negligible probability on the closest shell, but most of the transport cost still comes from coordinates near their minimum distances.
Can hardness persist when several distance levels contribute substantially to the cost?

\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}